\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=1.1in,top=1.07in,bottom=1.08in,headheight=14pt,headsep=14pt]{geometry}
\usepackage{xcolor}
\definecolor{link}{HTML}{164D60}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,pdfencoding=auto,psdextra]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\B}{\mathcal B}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\avg}{\operatorname{avg}}
\newcommand{\diam}{\operatorname{diam}}

\hypersetup{pdftitle={Beyond the Halo Conjecture: Convex Bases and Solyanik Estimates},pdfauthor={Fengyou Sun}}
\title[Convex bases and Solyanik estimates]{Beyond the Halo Conjecture: Convex Bases and\\ Solyanik Estimates}
\author{Fengyou Sun}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
For the uncentered maximal operator associated with all translates
and positive dilates of a family of bounded open convex sets in
$\R^d$, a finite Tauberian constant at one level implies boundedness
on every $L^p$ above one. We give a geometric characterization by
successive restrictions on ratios of widths. The same decomposition
gives a polynomial bound in $(p-1)^{-1}$, a submultiplicative
estimate for the halo function and power decay of the Tauberian
excess at one. We construct a common shear for several blocks of
coordinates. In the estimate near one, comparison with the product
of the block marginals gives a multiplier vanishing on each block
axis. We quantify the relative error in the excess for inner,
outer and fractional grid approximations. For products of $C^{1,1}$ convex
bodies we obtain the sharp exponent even when the scales
are coupled. We also bound the covering numbers of the admissible
directions and compute the limiting slope of the excess for
nonatomic measures. Other applications concern exact testing
coefficients and cubes with a doubling measure.
\end{abstract}
\maketitle

\section{One test and two ends of the halo}
Let $\B$ be a nonempty family of bounded open convex sets of
positive volume in $\R^d$ containing all translates and positive
scalar dilates of its members. We call this invariance under
homotheties. Every point in a member can use it as an averaging
set, the Busemann--Feller convention. In particular a ball
may be used by any observer it contains. Write
$\avg_R g=|R|^{-1}\int_R g$ for the Lebesgue average and put
\[
 M_\B f(x)=\sup_{x\in R\in\B}\frac1{|R|}\int_R |f|,\qquad
 C_\B(\alpha)=\sup_{0<|E|<\infty}
 \frac{|\{M_\B\ind_E>\alpha\}|}{|E|},\qquad
 \Phi(t)=C_\B(1/t)
\]
for $0<\alpha<1$ and $t>1$. Set $\Phi(t)=t$ on $[0,1]$.
The density basis condition means that, for every measurable $E$,
$\avg_R\ind_E\to\ind_E(x)$ for a.e.\ $x$ as $x\in R\in\B$ and
$\diam R\to0$. The exceptional null set may depend on $E$.

A single finite value of $C_\B$ is a restriction on the shapes
that can occur together. For example, axis-parallel rectangles
pass the test even when their eccentricities are unbounded.
We ask what the test forces when the shapes and orientations
are allowed to vary together.

\begin{theorem}\label{main}
For $\B$ as above, the following conditions are equivalent.
\begin{enumerate}
\item $C_\B(\alpha_0)<\infty$ for some $0<\alpha_0<1$.
\item $\B$ is a density basis.
\item $M_\B$ is bounded on $L^p$ for some $1<p<\infty$.
\item $M_\B$ is bounded on $L^p$ for all $1<p\le\infty$.
\item $C_\B(\alpha)\to1$ as $\alpha\uparrow1$.
\end{enumerate}
Under these conditions there exist $A<\infty$ and $b>0$ such that
\begin{align}
 \|M_\B\|_{p\to p}&\lesssim(p-1)^{-A} &&(1<p\le2),\label{polynorm}\\
 \Phi(t)&\lesssim t(1+\log t)^A,\quad
 \Phi(st)\lesssim\Phi(s)\Phi(t) &&(s,t>1),\label{polyhalo}\\
 C_\B(1-\delta)-1&\lesssim\delta^b &&(0<\delta<1/2).\label{solbound}
\end{align}
The exponents and implicit constants may depend on
$d,\alpha_0,C_\B(\alpha_0)$.
The basis differentiates every $L^p_{\rm loc}$ function for $p>1$.
\end{theorem}

Hagelstein and Stokolos \cite{HagelsteinStokolos2009} obtained
large-exponent bounds from a Tauberian test. They asked for an
all-exponents dichotomy in \cite{HS}. For the plane see also
Solyanik \cite{Sol}, who gives sharper endpoint information in
terms of planar rank. Theorem~\ref{main} gives the all-exponents bound in
\cite[Problem~6]{Overview} and the limit at one in
\cite[Conjecture~2]{SolHP}. Corollary~\ref{artnear:dyadic}
gives a rate for the lacunary rectangles of
\cite[Problem~9]{Overview}. For inputs of positive finite measure,
a fixed expansion factor $\gamma>1$ at every level would force
$C_\B(\alpha)\ge\gamma$ throughout $(0,1)$. For an invariant
convex density basis this contradicts condition (5). Thus the
premise of \cite[Problem~10]{Overview} and
\cite[Conjecture~3]{SolHP} cannot occur for such tests. The role of invariance in
\cite[Problem~7]{Overview} is addressed after
Corollary~\ref{artnear:dyadic}.
See \cite{SolCont} for the relation to interior continuity.

The original Halo question concerns differentiation of all $f$
with $\Phi(|f|)$ locally integrable \cite{guzman}. Theorem~\ref{main}
gives the power implication in \cite[Question 11.1]{goel} for
$p>1$ without requiring $\Phi(t)\lesssim t^p$. Section~\ref{art:lp}
also treats $p=1$ under the linear bound. The exponent in \eqref{polyhalo} need not describe the
actual growth of $\Phi$, so the endpoint question for arbitrary
convex bases remains. All averages here are Lebesgue averages. The
companion paper \cite{companion} treats signed Denjoy--Khinchin
increments on intervals and signed box integrals in higher
dimensions. It studies a limit in the translation and dilation
parameters.

The proof proceeds in three steps. Section~\ref{artgeo:section}
bounds the branching of the shears needed to put ellipsoids into
common coordinates. Section~\ref{art:lp} uses the resulting
decomposition to localize frequencies by relative widths.
Section~\ref{artnear:sec} applies this induction to the excess
near one by comparing a measure with the product of its block
marginals. The companion paper \cite{Third} studies centered
balls and nonconvex examples.

For the uncentered operators on open sets, strict superlevel
sets are open unions. Countable subcovers and
increasing finite unions suffice for all distribution estimates.
Our background facts are elementary measure theory and probability,
linear algebra, the implicit
function theorem, Fourier inversion and Plancherel's theorem.
The proofs below include the geometric decomposition, the
odd-map argument, the product multiplier bound and the covering
estimates. The companion papers are cited only for context.

\section{A single indicator test forces finite depth}\label{artgeo:section}

Let $E_i=T_i B_d$ for the open unit ball $B_d$ and invertible $T_i$.
Allow a common invertible change of coordinates on the left of the
matrices. Partition the coordinates into blocks $S$ and write
$T_{i,S}$ for the rows indexed by $S$. Use lengths $L_{i,S}$ satisfying
\begin{equation}\label{artgeo:round}
 c L_{i,S}|w|\le |T_{i,S}^{\mathsf t}w|\le C L_{i,S}|w|
                            \qquad(w\in\R^{|S|}).
\end{equation}
The norm without a subscript is Euclidean.
We write $X\lesssim Y$ for $X\le C'Y$ with a uniform constant
and $X\asymp Y$ for the two inequalities. There is no angle
condition between different blocks of rows. We use the same definition
on $n$ active rows ($1\le n\le d$), partitioning just these rows
and allowing common changes in $\operatorname{GL}_n(\R)$ on them.
The matrices in the estimates still have $d$ columns. We keep
$T_i$ for the full invertible matrix in the current coordinates.
Changing its representation of the same ellipsoid multiplies
$T_i$ on the right by an orthogonal matrix, preserving
\eqref{artgeo:round} after every common row operation.

\begin{definition}\label{artgeo:def}
Fix integers $D\ge0$, $P\ge1$ and $0<c\le C$. A finite list
has depth at most $D$ with bounds $(P,c,C)$ if it
splits into at most $P$ pieces, each with common coordinates and
blocks as above satisfying \eqref{artgeo:round}. At depth
zero each piece has one block. At positive depth, within each
piece, for every ordered pair of distinct blocks $S,J$ and integer
$k$, the sublist with
$2^k\le L_{i,S}/L_{i,J}<2^{k+1}$ must have depth at most $D-1$
with the same bounds.
Coordinates and partitions may be chosen anew on each such sublist.
Uniform depth for a family means that the same $D,P,c,C$ work
for every finite list, allowing arbitrary condition numbers of
the coordinate changes.
\end{definition}
Subsets inherit depth by restricting the entire decomposition.
Depth may be increased freely, since a one-block piece has no pairs
to test. Individual positive scalar rescaling preserves the bounds
by multiplying every length at every node by the same scalar for
that item.
Rounding each length down to a power of two costs only bounded
refinements. Indeed a new ratio $2^k$ meets only the old octaves
$k-1,k$. Use the two old partitions side by side, intersected with
the new sublist. Each resulting piece still comes from a single old
node, so at the next restriction there are again at most two old
octaves per piece. Thus $2P$ and $2C$ suffice at every depth,
leaving $c,D$ unchanged. Once rounded, the decomposition is kept throughout an
induction on its depth.

For example consider all diagonal ellipsoids. Start with one
block per coordinate and use the semiaxes as lengths.
When one ratio lies in an octave $[2^j,2^{j+1})$, multiply the rows in the numerator by $2^{-j}$. Merge the two
blocks using the denominator length. The new rows remain mutually
orthogonal, and the bounds within one block worsen by a factor
at most two. Each restriction removes one block, so $D=d-1$,
$P=1$, $c=1$ and $C=2^{d-1}$ suffice. For general ellipsoids
the comparable row lengths after such a rescaling give no lower
bound on the smallest singular value. The next two lemmas
address this difficulty.

\begin{theorem}\label{artgeo:depth}
For this theorem $\B$ may be any homothecy-invariant family of
nonempty bounded open sets. Assume $C_\B(\alpha)<\infty$ at one
$0<\alpha<1$. If $R_i\in\B$,
$R_i\subset b_i+E_i$ and $|R_i|\ge\eta|E_i|$ for a common
$\eta>0$, then the $E_i$ have uniform depth, depending only on
$d,\alpha,C_\B(\alpha),\eta$.
\end{theorem}

We keep the test in the original dimension throughout. For every
invertible linear map $U$, applying $U$ to the sets and input preserves
all relative volumes and maps each halo to the corresponding halo for
$U\B$. In particular $C_{U\B}(\alpha)=C_\B(\alpha)$. Coordinate
changes on the active rows act by the identity on the other rows.

\subsection{Branching}
Work with $n$ active coordinates $(x,z)$, $2\le n\le d$, where
$x\in\R^{n-1}$ and $z\in\R$. Fix a block $S$ among the $x$ coordinates
satisfying \eqref{artgeo:round}. Write $J$ for the other $x$
coordinates. For $v\in\R^J$ let $\theta_i(v)\in\R^S$ minimize
$|T_i^{\mathsf t}(e_z-v-\theta)|$ in Euclidean norm, extending vectors
by zero. Put
\[
 r_i(v)= L_{i,S}^{-1}
       |T_i^{\mathsf t}(e_z-v-\theta_i(v))|_\infty .
\]
In fact $\theta_i(v)=(T_{i,S}T_{i,S}^{\mathsf t})^{-1}
T_{i,S}T_i^{\mathsf t}(e_z-v)$ by the normal equations.
The residual is orthogonal to the span of the rows in $S$.
Its maximum norm gives piecewise linear formulas.

Fix $0<\tau<1/2$. Let $R_S(I)$ be the greatest height of a complete
binary tree with leaves in the list $I$ satisfying the following rule.
Both children occur at each internal vertex and all leaves are at
the same depth.
At each internal vertex choose $v$ and $u_0,u_1\in\R^S$ with
$b=|u_0-u_1|>0$. Each leaf $i$ below child $l$ must satisfy
\begin{equation}\label{artgeo:fork}
                    |\theta_i(v)-u_l|+r_i(v)\le\tau b.
\end{equation}
The slope $v$ may vary at every vertex. Height counts the internal
vertices on a path. The branches have disjoint index sets by the triangle inequality and
$2\tau<1$, so the rank is finite for a finite nonempty list. At
height zero a single leaf suffices. Restricting the list cannot
increase the rank so long as the coordinates, lengths and $\tau$
are unchanged. In particular, throughout any rank comparison we
keep the original representatives $T_i$. The maximum norm in $r_i$
can change under a right orthogonal transformation even though
the ellipsoid does not.

\begin{lemma}\label{artgeo:rank}
Under the hypotheses of Theorem~\ref{artgeo:depth}, there exist
$0<\tau<1/2$ and $R_*<\infty$ such that $R_S(I)\le R_*$ for
all finite lists $I$, choices of active coordinates and blocks $S$
as above. These constants depend only on the data of the theorem
and $c,C$ in \eqref{artgeo:round}. One may use the same constants
after any common invertible change of ambient coordinates for
which the block bounds hold.
\end{lemma}
\begin{proof}
We adapt the alternating intervals of Solyanik \cite[Section~2]{Sol}
using separate phases and transverse slopes. Fix a large target
height $m$, then choose $\tau$ sufficiently small. Color the lines
of the differences $u_0-u_1$ using an $N$-point $\tau$-net of unit
vectors up to sign, taking the largest net size needed in
dimensions $1,\ldots,d-1$. Height $Nm$ gives a monochromatic subtree of
height $m$, allowing skipped vertices and keeping both branches at
each chosen vertex. Indeed the sum over colors of the largest
extractable heights is at least the original height. Take the
coordinatewise maximum of the two child vectors. If they differ,
its sum exceeds the smaller sum by at least one. If equal, increase
the entry for the present color by one. This proves the assertion
inductively. Use descendant leaves at the new ends. The condition
\eqref{artgeo:fork} is inherited at every retained vertex because its two
new branches lie in the corresponding old branches.

Rotate $a=x_S$ so all unit differences lie within $\tau$ of $\pm e_1$.
Here and throughout a rotation of rows is applied to the ambient
space and all prototypes at once. This rotates the least squares
coefficients and leaves the residual vectors unchanged.
Set $M=2+2C$. At each vertex independently average $\gamma$ uniformly
on $[0,2\ell)$, where $\ell=8\sqrt d\,Mb$. Branch $l$ succeeds if
\[
 z-v\cdot x_J-u_l\cdot a-\gamma\in
      \bigcup_{j\in\mathbb Z}[(2j+l)\ell,(2j+l+1)\ell).
\]
A point survives if some path succeeds throughout. For $|a|_\infty
\le M$ the branch tests each have probability $1/2$ and both hold
with probability $\beta=|(u_0-u_1)\cdot a|/(2\ell)$, since the
relative shift is less than $\ell$. Thus
$\beta=|a_1|/(16\sqrt d\,M)+O_d(\tau)$. For child survival
probabilities $p_0,p_1$ the parent probability is
$(p_0+p_1)/2-\beta p_0p_1$. This is increasing in both variables.
If $\beta_-,\beta_+$ are the smallest and largest overlaps over all
vertices at this point, then $0\le\beta_-\le\beta_+\le1/16$.
Indeed simultaneous success requires two child survivals and
both tests at the vertex. The two subtrees use independent
phases and are independent of the phase at the vertex. Thus comparison with $m$ iterations of
$p\mapsto p-\beta_\pm p^2$ from $p=1$ gives
\[
 \frac{1}{1+2m\beta_+}\le\Pr(\text{survival})
                  \le\frac{1}{1+m\beta_-},
\]
since one step increases $1/p$ by $\beta/(1-\beta p)$.
At a leaf there are no remaining tests, so its subtree has
survival probability one.
For $\tau\le m^{-2}$ both bounds are comparable to
$(1+m|a_1|)^{-1}$ uniformly in the other coordinates. Indeed
$m\beta_\pm$ differs from $m|a_1|/(16\sqrt d\,M)$ by $O_d(1/m)$,
and both quantities are nonnegative.

Demanding distance at least $D_0\tau\ell$ from interval ends along
one surviving path costs probability at most $2mD_0\tau$. Indeed
sum over $2^m$ paths and $m$ choices of a vertex, using probability
at most $D_0\tau$ for success within its forbidden margin and
$2^{1-m}$ for success at the other vertices of that path. For
example take $D_0=2(\sqrt d+C)$ and $c_0=1/(100D_0)$. Since
$(1+2m\beta_+)^{-1}\ge(1+m/8)^{-1}$, taking $\tau=c_0m^{-2}$
retains at least half the lower bound.

Let $K$ be the points surviving with margin for $|a|_\infty<1$
and all other coordinates of absolute value below $H$. At each
such point take a successful leaf $i$ and translate $R_i/L_{i,S}$
to place any one of its points there. Displacements to the rest of the
copy belong to $2E_i/L_{i,S}$. Their $a$ components have norm at
most $2C$. For each vertex of the path the change of the tested
scalar is at most
\[
 \frac{2}{L_{i,S}}|T_i^{\mathsf t}(e_z-v-u_l)|
 \le 2\sqrt d\,r_i(v)+2C|\theta_i(v)-u_l|
 \le 2(\sqrt d+C)\tau b.
\]
This is strictly smaller than $D_0\tau\ell$ for a fixed sufficiently
large $D_0$. Before choosing any phase, fix $H\ge1$ larger than
the maximum displacement in the remaining coordinates over the
finite list. The whole translated copy survives without margin in
the box with bounds $M,2H$.

Take as input $F$ the surviving points in the larger box with
$|a_1|>\lambda$, for small fixed $\lambda>0$. For a uniform point $u$ of $B_d$, the first coordinate of
$T_i u/L_{i,S}$ has the law of $a_*u_1$, with
$a_*=|T_i^{\mathsf t}e_1|/L_{i,S}\ge c$. Slicing the ball bounds
the density of this coordinate, also after translation, by
$C_d/c$ with $C_d=|B_{d-1}|/|B_d|$.
Hence the strip removes at most $2C_d\lambda/(c\eta)$ of the volume
of the copy of $R_i$. Choose this less than $1-\alpha$.
The copy then has average of $\ind_F$ strictly above
$\alpha$, so $|K|\le C_\B(\alpha)|F|$ for every phase choice.
This uses only the existence of a witness at each point.
The sets $K,F$ are jointly Borel in point and phases by the
finite tree tests. Integration of the survival estimates gives
\[
 \mathbb{E}|K|\gtrsim H^{d-|S|}\frac{\log(1+m)}m,\qquad
 \mathbb{E}|F|\lesssim_\lambda H^{d-|S|}/m .
\]
Here the integrals in $a_1$ are controlled by integrating
$(1+m|a_1|)^{-1}$ on $(-1,1)$ and $\{\lambda<|a_1|<M\}$,
respectively. The other coordinates give fixed factors and the
common power of $H$. Thus $\log(1+m)\lesssim_\lambda C_\B(\alpha)$,
impossible for a sufficiently large $m$ fixed in terms of the
stated data. In choosing $m$, the constants in these two integral bounds
are independent of the net and of the unused coordinates, since
the factors involving $H$ cancel. Choose $\lambda$ first, then
$m$ large enough for the contradiction, then
$\tau=c_0m^{-2}$ and finally the net. This gives a uniform bound
$Nm$ for the rank.
\end{proof}

\subsection{One shear for all blocks}
Partition the base coordinates $x$ into blocks as in
\eqref{artgeo:round}. For each block $S$ and nonempty $G\subset I$
with $R_S(G)=R_S(I)$ fix $i_G\in G$ and write
\[
 D_G(v)=\max_{i\in G}|\theta_i(v)-\theta_{i_G}(v)|_\infty
                              +\max_{i\in G}r_i(v).
\]
\begin{lemma}\label{artgeo:shear}
There is a $q\in\R^{n-1}$ such that simultaneously for all such $S,G$,
with $v=q_J$,
\[
          |q_S-\theta_{i_G}(v)|_\infty\le 2A D_G(v),
                   \qquad A=3\sqrt d/\tau .
\]
\end{lemma}
\begin{proof}
For fixed $S,v$ the closed cubes with centers $\theta_{i_G}(v)$
and radii $A D_G(v)$ meet pairwise. Indeed, for disjoint cubes
indexed by $G,G'$ the distance $b$ of their centers exceeds
$A(D_G+D_{G'})$. On $G$ the left side of \eqref{artgeo:fork}
with its own center is at most $\sqrt d\,D_G<\tau b$, and likewise
on $G'$. Thus $G,G'$ are disjoint since $2\tau<1$. Joining their
full-rank trees at this new vertex would raise the rank of $I$.
Intersecting intervals
coordinate by coordinate gives a common point.

Replace $e_z$ in both least squares formulas by $t e_z$. For $t\ne0$
the new cubes are $t$ times those at $v/t$, and at $t=0$ they still
intersect by continuity of the finite endpoint inequalities.
Here the subsets $G$ and indices $i_G$ are those fixed before
introducing $t$. No new ranks are computed at $t=0$.
Let $m_S(v,t)$ be the coordinatewise midpoint of their intersection.
It is continuous, odd in $(v,t)$ and piecewise linear with finitely
many pieces, since the centers are linear and the radii are even
maxima and sums of absolute linear forms. Write $m(q,t)_S=m_S(q_J,t)$.

We include the elementary odd-map argument used at this point
(the Borsuk--Ulam theorem in the form of
\cite[Corollary~2B.7]{Hat6}). A continuous odd map
$F:S^{n-1}\to\R^{n-1}$ has a zero. To see this, use the boundary
of $[-1,1]^n$ as the sphere by radial projection and suppose there
is no zero. Triangulate the product of this boundary with $[0,1]$
by the barycentric subdivision of the product faces and then by
further subdivisions. This respects $(x,s)\mapsto(-x,s)$, is as
fine as desired, and each simplex projects into one cube facet. To see the mesh
claim, in an $n$-simplex the barycenters of two nested faces
are at most $n/(n+1)$ times its diameter apart, by writing
the larger barycenter as a convex combination of the smaller
one and the barycenter of the remaining vertices. Iterate after
the first triangulation.
At the lower end prescribe a generic linear projection
$G:\R^n\to\R^{n-1}$ of rank $n-1$, and at the upper end prescribe
values close to $F$ at the vertices. Extend by odd vertex values
throughout and by affine interpolation on simplices. By uniform
continuity, a fine enough mesh and small perturbations keep the top
free of zeros.

Make the choices so that on each simplex the images of any at most
$n-1$ vertices are linearly independent and those of any $n$ vertices
are affinely independent. On the bottom this is possible since each
simplex has linearly independent vertices in a common affine facet
missing the origin. Each required rank condition excludes only a
proper algebraic set of projection matrices. For all other vertices
choose generic values in antipodal pairs. No simplex contains both
members of a pair, so the same finite genericity argument applies. In particular the
already fixed bottom images in each condition can be extended to
the required independent tuple, so the excluded algebraic sets
are proper even with the bottom data fixed.
Zeros avoid the $(n-2)$-skeleton. In any $n$-simplex meeting the
zero set, the zeros form a line segment joining interior points of
two different facets, since the affine restriction to each facet
has full rank. Each zero in a facet interior belongs to exactly one segment in
each incident $n$-simplex. Indeed the zero line is transverse to
the facet by full rank there, and hence enters that simplex.
An interior facet has two incident simplices and a boundary facet
has one, by the product triangulation. Thus the only endpoints
of the resulting polygonal curves are the two points
where $\ker G$ meets the bottom cube boundary. The arc joining them
must map to itself with its endpoints exchanged. This would give a
fixed point on the arc, impossible for the indicated involution.

Returning to the shear, fix $a_I,b_I>0$ with $D_G(v)\ge a_I(1+|v|)$ and
$|m_S(v,1)|\le b_I(1+|v|)$ simultaneously for all $S,G$.
Indeed, with $\sigma_{\min}(T_i)$ the least singular value,
\[
 r_i(v)\ge \frac{\sigma_{\min}(T_i)}{\sqrt d\,L_{i,S}}
             \sqrt{1+|v|^2},
\]
since subtracting the minimizing vector leaves the entries $1,-v$
unchanged. The upper bound follows from the finite formulas.
Choose $0<\epsilon<1/2$ with $2\epsilon b_I\le A a_I$ and
$1-\epsilon$ outside the spectra of the finitely many matrices
representing the linear pieces of $q\mapsto m(q,0)$. By the odd-map assertion the map
\[
 S^{n-1}\longrightarrow\R^{n-1},\qquad
             (q,t)\longmapsto(1-\epsilon)q-m(q,t)
\]
has a zero. The spectral choice excludes $t=0$, even on boundaries
between pieces. Indeed one may use the formula on any piece
whose closure contains the point. The parameter $t$ is therefore
nonzero. Since $m$ is positively homogeneous and odd, division by
$t$ and renaming give $(1-\epsilon)q=m(q,1)$. Thus
\[
 |q_S-\theta_{i_G}(q_J)|_\infty
 \le A D_G(q_J)+\epsilon |q_S|
 \le A D_G(q_J)+2\epsilon b_I(1+|q_J|)
 \le 2A D_G(q_J).
\]
Here $|q_S|\le 2|m_S(q_J,1)|$, with Euclidean norm on the
right, follows from the fixed point equation and $\epsilon<1/2$.
The auxiliary constants and $q$ may depend on the conditioning
of the list. The factor $2A$ is uniform.
\end{proof}

Here is the role of full rank in the next induction. Fix a block
$S$ and a scale $h>0$ and put $v=q_J$. If $G\subset I$ is
nonempty and, for some $\delta>0$,
\[
 \max_{i,j\in G}|\theta_i(v)-\theta_j(v)|_\infty\le\delta h,
 \qquad
 \max_{i\in G}r_i(v)\le\delta h ,
\]
then either $R_S(G)<R_S(I)$ or every $i\in G$ satisfies
\[
  |q_S-\theta_i(v)|_\infty\le (4A+1)\delta h .
\]
Indeed at full rank the two displayed bounds imply $D_G(v)\le
2\delta h$, so the shear lemma applies to the preassigned index
$i_G$ and the triangle inequality does the rest. This conclusion
uses the shear chosen for $I$ before the sublist $G$ is known.
The small residual alone would give no control on the distance to
this particular shear.

\begin{proof}[Proof of Theorem~\ref{artgeo:depth}]
Induct on the number $n$ of active rows of the ambient matrices.
For one row take its norm as length. For $n$ rows apply the induction
hypothesis to the first $n-1$, extending all coordinate changes by
the identity on the remaining coordinates. This never requires a test
on a projected set. Work on a piece of this base decomposition, and
induct lexicographically on its remaining depth $D$ and
$\sum_S R_S(I)$. The induction applies to every nonempty sublist
of that piece with the inherited base decomposition. In particular
we only restrict the list when taking a ratio octave, and need no
lower bound on the size of the restricted list. Use common bounds $c,C$ throughout the base
decomposition and fix the corresponding $\tau,R_*$ once. During
the rank induction keep the base coordinates, blocks and lengths
fixed, always computing ranks before the new shear.
The shear at a new rank step is chosen for the current sublist,
so the conclusion of Lemma~\ref{artgeo:shear} then applies to
\emph{every} further subset keeping the current rank. No common
choice over distinct steps is used.

Shear $z$ to $z-q\cdot x$ by Lemma~\ref{artgeo:shear} and take a
separate last block of length $H_i=|T_i^{\mathsf t}(e_z-q)|$.
Ratios between old blocks lead to a lower base depth, undoing the
shear. For a new ratio fix $h\le H_i/L_{i,S}<2h$ with
$h$ dyadic and put $v=q_J$.
For the inverse ratio split among at most two such octaves,
since inversion of $[2^j,2^{j+1})$ gives
$(2^{-j-1},2^{-j}]$.
Take $\delta>0$ sufficiently small in terms of $d,c,C,A$.

Split off the sublist $r_i(v)\ge\delta h$. On it divide the
sheared coordinate by $h$ and
merge it into $S$ with length $L_{i,S}$. Its row has norm at most
$2L_{i,S}$ and distance at least $\delta L_{i,S}$ from the old row
space of $S$. Indeed the Euclidean norm of the residual is at least its maximum
norm. For a linear combination of these rows of norm $Z$ with
coefficients $(w,t)$, perpendicular projection gives
$|t|\le Z/(\delta L_{i,S})$. Subtraction and \eqref{artgeo:round}
give $|w|\le (1+2/\delta)Z/(c L_{i,S})$. The upper bound follows
by the triangle inequality. This verifies \eqref{artgeo:round} for the enlarged block.
Every remaining ratio is an old base ratio. Thus at depth $D=0$
this merge finishes the construction, and otherwise a further
ratio restriction permits a restart at base depth $D-1$ after
undoing these changes in the last row.

On the complementary sublist, Pythagoras gives
\[
 H_i^2=|T_i^{\mathsf t}(e_z-v-\theta_i(v))|^2+
       |T_{i,S}^{\mathsf t}(\theta_i(v)-q_S)|^2 .
\]
The first term is below $d\delta^2 h^2 L_{i,S}^2$.
Thus \eqref{artgeo:round} gives
\[
 \frac{\sqrt{1-d\delta^2}}C h\le |\theta_i(v)-q_S|
                                      \le 2h/c.
\]
Take $\sqrt d\,\delta\le1/2$ and $4A\sqrt d\,\delta<1/(2C)$.
A grid of half-open cubes of side $\delta h$ partitions
the possible values of $\theta_i(v)$ into at most
$B_*=(2+\lceil4/(c\delta)\rceil)^d$ classes, by the upper bound. If any resulting nonempty sublist $G$
retains full $S$-rank, then $D_G(v)\le2\delta h$ and
Lemma~\ref{artgeo:shear} gives $|\theta_{i_G}(v)-q_S|\le
4A\sqrt d\,\delta h$, a contradiction. Other ranks cannot
increase. Undo the shear and use the rank induction.

To count the restrictions, take $R_*$ integral and put
$L=dR_*+2$. Assign the integer $DL+\sum_S R_S(I)+2$
to a piece before shearing, and $DL+1$ to a merged piece.
Following a ratio restriction to a lower rank or to a merged
piece strictly decreases this integer.
For a ratio among old blocks the induction hypothesis on the
base applies to their full ratio sublist and hence to its
intersection with any merged class. The new base blocks may
differ from the previous ones. After this old ratio restriction the restart has value at most
$(D-1)L+dR_*+2=DL$. Thus initial base depth $D_0$ gives
depth at most $(D_0+1)L$. If each base partition uses at most
$P_0$ pieces, then $\max\{P_0,2(B_*+1)\}$ pieces suffice at
every node. In fact a new ratio uses at most two octaves,
each with one merged class and at most $B_*$ classes restarting
at smaller rank in the same base piece. Each restart of that
kind begins with one shear, without a new base partition.
An old ratio uses only a base partition. Empty sublists can be
omitted. Thus the bounds are per node, as required in
Definition~\ref{artgeo:def}. Enlarged block constants depend only on
$d,c,C,\delta$ and are never used to start a new rank induction.
All coordinate changes made along a fixed branch
are common to the list at that node, even when the branch was
chosen by a condition on the last row. For each fixed $n$ the
base constants come from $n-1$, the rank bound uses just those
constants and the testing data, and only then are the constants
for $n$ rows chosen. Taking $n=d$ completes the proof.
\end{proof}

\begin{corollary}[Large intersections]\label{artgeo:cores24}
In Theorem~\ref{artgeo:depth} one may replace
$R_i\subset b_i+E_i$ by
$|R_i\cap(b_i+E_i)|>\alpha |R_i|$, keeping
$|R_i|\ge\eta|E_i|$. No uniform gap above $\alpha$ is required.
\end{corollary}
\begin{proof}
Normalize one $b_i+E_i$ to $B_d$ by an affine map and denote
the transformed member by $R$. The transformed family is still
invariant and has the same testing constant. We use this change
separately for each member only to prove containment. For every $|v|<1$ and $1\le s\le2$,
$v+sR$ has more than an $\alpha$ fraction of its volume in $3B_d$.
Thus for each $y\in R$ the halo of $3B_d$ at level $\alpha$
contains $[y,2y]+B_d$. This tube contains a cylinder of volume
$|y|\,|B_{d-1}|$ (take $|B_0|=1$), so
$|y|\,|B_{d-1}|\le C_\B(\alpha)3^d|B_d|$.
Returning to the original coordinates gives
$R_i\subset b_i+K E_i$ for
$K=1+3^d C_\B(\alpha)|B_d|/|B_{d-1}|$.
Apply Theorem~\ref{artgeo:depth} simultaneously to the original
list with ellipsoids $K E_i$ and volume
ratio $\eta/K^d$, then rescale. Only this last application
requires the lower volume bound.
\end{proof}

\section{Maximal estimates from depth}\label{art:lp}

We recall the one-dimensional estimates used here and below. For
$g\ge0$ in $L^1(\R)$ the supremum of the averages over intervals
$[x,y]$, $y>x$, exceeds $t>0$ precisely where
$F(x)<G(x)$, for $F(x)=\int_{-\infty}^x g-tx$ and
$G(x)=\max_{y\ge x}F(y)$. The maximum exists since
$F(+\infty)=-\infty$. The running maximum is continuous and
locally constant on this open strict set, by continuity of $F$
and attainment strictly to the right there. Since $F$ tends to
$+\infty$ at $-\infty$ and $G$ tends to $-\infty$ at $+\infty$,
each component is bounded with equal endpoint values of $F$.
Integrating $g$ on the components gives exactly $t$ times their
total length. The analogous left estimate follows by reflection.
Thus the uncentered interval maximal function, which is the
maximum of the two one-sided suprema by splitting and approximation,
has weak constant at most two.

Here is also the differentiation argument used below. For a finite
list of open axis-parallel cubes, retain disjoint cubes in order of
decreasing side, skipping each cube meeting a previously retained one.
Each skipped cube lies in the concentric triple of a retained cube.
Applying this to cubes where the average of $|f|$ exceeds $t$ and
exhausting the open superlevel gives a weak bound $3^d$ for the
uncentered cube maximal operator $M_c$. For $f$ integrable and $b$
continuous with compact support, the upper limit of the averages
of $|f-f(x)|$ over shrinking cubes containing $x$ is bounded by
$M_c(f-b)(x)+|f(x)-b(x)|$. Its superlevel at $t>0$ therefore
has outer measure at most $2(3^d+1)\|f-b\|_1/t$. Approximation
in $L^1$ gives differentiation almost everywhere. Localize to
larger cubes for locally integrable inputs. This includes dyadic
subcubes of each fixed parallelepiped by a change of coordinates
and omission of the countably many boundary planes. On the line
each one-sided oscillation average is bounded by twice the
corresponding symmetric average.

For $g=\ind_E$ the two strict sets at
$t<1$ each contain almost all of $E$ by differentiation and each
has measure $|E|/t$. Their union outside $E$ therefore has measure at
most $2(t^{-1}-1)|E|$. For general $g\ge0$ one obtains strong norm
$O((p-1)^{-1})$ for $1<p\le2$ by applying weak type at $t/2$ to
$g\ind_{\{g>t/2\}}$ and integrating against $pt^{p-1}dt$.
Iteration in $d$ coordinates bounds averages on products of
intervals, and yields the strong maximal norm $O_d((p-1)^{-d})$.
Indeed take rational interval endpoints, dominate the fixed product
average by successive one-coordinate maxima, and use Fubini on
each of the countably many tests. Arbitrary open rectangles follow
by approximation with rational endpoints.

\begin{theorem}\label{art:analytic}
For ellipsoids of uniform depth, including all translates and positive
dilates, the uncentered maximal operator $M_{\rm ell}$ satisfies
\[
 \|M_{\rm ell}\|_{L^p\to L^p}\le C(p-1)^{-A}\quad(1<p\le2),
 \qquad \Phi_{\rm ell}(t)\lesssim t(1+\log t)^A
\]
with $A=d(4D+1)$ at depth $D$. It is bounded on every $L^p$, $1<p\le\infty$.
\end{theorem}
\begin{proof}
Fix a finite list of matrices and include every scale and translate
of each ellipsoid. We induct on the depth of this list, with constants
depending only on $d,D,P,c,C$ from Definition~\ref{artgeo:def}.
We work with the already rounded tree, with bounds enlarged once as
explained after that definition. A descendant is taken from this
tree, without rounding a second time. Arbitrarily many copies of
an item may follow its branches since scalar rescaling leaves
all ratios unchanged. In particular, only the representative
matrices need dyadic lengths. The free scale $s$ below is applied
after the decomposition. Common coordinate changes
preserve operator norms, and a bounded number of pieces costs a bounded
factor. One block reduces to balls by \eqref{artgeo:round}, with
bounded volume ratio. For instance, the uncentered ball maximal
operator is majorized by a dimensional constant times the strong
maximal operator by enclosing balls in cubes. For several blocks
use the rounded decomposition. Write $T_i=K_iW_i$ where
$K_i=\operatorname{diag}(L_{i,S}I_S)$ has dyadic lengths. Then
$\|W_i\|\lesssim1$, without any bound on the inverse.
We use the Fourier transform with phase $-2\pi i x\cdot\xi$.
We may first work with $f\in L^2\cap L^p$. The estimates extend by
truncating $|f|$ increasingly on expanding balls, since monotone
limits commute with the suprema of these positive averages.

Choose a nonnegative Schwartz probability density $\psi$ with
smooth compactly supported Fourier transform and positive minimum
on $\overline{2B_d}$, by squaring the modulus of a suitably rescaled band-limited
Schwartz function nonzero at the origin. More explicitly, take
the inverse transform of a smooth compactly supported function of
integral one, replace its argument $x$ by $c_* x$ with $c_*>0$
small, square its modulus and normalize the integral to one. For $s>0$ write
\[
 P_{i,s}g(x)=\int\psi(u)g(x-sT_iu)\,du.
\]
Then $\sup_{i,s}P_{i,s}|f|$ is comparable to $M_{\rm ell}f$.
Indeed any translate of $sE_i$ containing $x$ lies in $x+2sE_i$.
For the reverse inequality, sum the rapidly decaying majorants of
$\psi$ over dyadic shells. For each unordered pair of different
blocks fix an ordering $(S,J)$ and use a smooth cutoff in
$2^k|\xi_S|/|\xi_J|$ equal to one on $[1/B,B]$ and zero outside
$[1/(2B),2B]$, where $2^k=L_{i,S}/L_{i,J}$ and $B>2dC/c$.
Let $Q_i$ be one minus the product of the complementary cutoffs.
Symbols can be defined arbitrarily on null coordinate planes.
Where $Q_i\ne1$, put $a=\max_S L_{i,S}|\xi_S|$. All the other
block sizes are less than $a/B$, so by \eqref{artgeo:round}
\[
 |T_i^{\mathsf t}\xi|\ge (c-dC/B)a\gtrsim |K_i\xi|.
\]
With $H$ a smooth cutoff in $sK_i\xi$ equal to one on a sufficiently
large ball and supported on twice that ball, we have
\[
                 P=HP+P Q_i-HP Q_i,\qquad P=P_{i,s},
\]
since $(1-H)(1-Q_i)\widehat\psi(sT_i^{\mathsf t}\xi)=0$.
Here $P$ denotes the averaging operator and $H,Q_i$ act as
Fourier multipliers.
The kernel of $HP$ is uniformly Schwartz in $sK_i$ coordinates
since its multiplier there is a fixed cutoff times a smooth function
of $W_i^{\mathsf t}\xi$. Thus $|HPg|\lesssim M_{\rm str}g$.
Here $M_{\rm str}$ is a single strong maximal function for this
whole piece, since every $sK_i$ preserves its coordinate axes.
More explicitly, in the variable $\eta=sK_i\xi$ the multiplier
of $HP$ is $H_0(\eta)\widehat\psi(W_i^{\mathsf t}\eta)$,
where $H_0$ is the fixed cutoff. Every derivative is bounded
on its support solely in terms of the upper bound for $\|W_i\|$.
The inverse transform in the original variable is therefore
bounded by
\[
 \frac{C_N}{|\det(sK_i)|}
          (1+|(sK_i)^{-1}x|)^{-N}.
\]
In particular a small determinant of $W_i$ introduces no loss.
The strong maximal function has norm
$O((p-1)^{-d})$ by iteration. In fact the kernel in normalized
coordinates is bounded by $C(1+|x|)^{-d-1}$, so summing over the
successive doubled coordinate boxes costs a convergent geometric
series.

Expand $Q_i$ by inclusion and exclusion into signed products $Q_\nu$,
where $\nu$ specifies a nonempty set of pairs and one octave per pair.
Use a single index for each distinct tuple over the whole piece.
Its symbol depends only on those pairs and octaves.
In particular the symbol is independent of the continuous
scale $s$, which cancels from every length ratio. All items using
it lie in the sublist obtained by fixing the octave of just one
of its pairs. This gives depth at most $D-1$, by the rounded
decomposition and inheritance by sublists.
We use
\begin{equation}\label{art:sq}
 \left\|\left(\sum_\nu |Q_\nu f|^2\right)^{1/2}\right\|_p
                  \lesssim (p-1)^{-2d}\|f\|_p,\quad 1<p\le2 .
\end{equation}
For any signs $\varepsilon_\nu$ the sum of symbols
$m_0=\sum_\nu\varepsilon_\nu Q_\nu$ satisfies, for every multi-index
$\gamma$,
\[
 \sup_{\xi_1\cdots\xi_d\ne0}
      |\xi^\gamma\partial^\gamma m_0(\xi)|\le C_\gamma .
\]
Indeed each pair admits boundedly many octaves on the supports
of its differentiated or undifferentiated cutoff. For each nonempty
set of pairs the product of these counts bounds the number of
distinct tuples at that frequency, even if many items share one
tuple. Differentiation
of a block norm costs inverse powers of that norm relative to
its size, which the coordinate factors absorb.
To see the uniformity in the octave, multiply the coordinates
of the two blocks by $|\xi_S|^{-1}$ and $|\xi_J|^{-1}$,
respectively, holding these normalizing numbers fixed at the
point of differentiation. On a fixed neighborhood of the two
resulting unit vectors the cutoff is a smooth function of the
ratio of their lengths with parameter
$2^k|\xi_S|/|\xi_J|$ in a fixed compact subinterval of $(0,\infty)$.
Its derivatives of each prescribed order are uniformly bounded
there. Returning to the original variables costs one inverse
block length per derivative, canceled by the corresponding
factor $|\xi_l|$ in the estimate. Leibniz's rule gives the same
bound for a product, including when its pairs share blocks. This is the smooth product
multiplier argument of \cite{Graf5}. Localize in each coordinate by
a smooth dyadic partition away from zero. On each normalized frequency
rectangle $|\xi_l|\asymp2^{j_l}$ expand the localized symbol in the
variables $\eta_l=2^{-j_l}\xi_l$ periodically on a larger fixed
box of side $L$. Its coefficients at $m\in\mathbb Z^d$ are $O_N((1+|m|)^{-N})$
by integration by parts. In the pairing insert a wider smooth product
annular cutoff on each input, equal to one on the localized support
and supported inside the period box. Put the Fourier modulation on
the first input. Specifically, let $B_{j,m}$ have multiplier
$e^{2\pi i m\cdot\eta/L}\prod_l\chi(\eta_l)$ with this wider
real one-dimensional cutoff $\chi$. On a finite grid of rectangles
the pairing is exactly
$\sum_{j,m}c_{j,m}\langle B_{j,m}f,B_{j,0}g\rangle$ by
Plancherel, where $c_{j,m}$ are the coefficients above. For example, the initial one-dimensional partition can be
generated by $\zeta(u)-\zeta(2u)$ with $\zeta$ smooth, one near zero
and zero outside a compact interval. The dyadic sum telescopes to
one off zero. The two cutoffs contribute $\prod_l\chi(\eta_l)^2$, equal to one on the
localized support and zero on the other periodic copies.
The series in $m$ is absolutely summable for Schwartz inputs.
Cauchy--Schwarz over rectangles at each spatial point
and H\"older in space bound the absolute pairing with $g$ by
\[
 C_N\sum_m(1+|m|)^{-N}
 \left\|\Big(\sum_j |B_{j,m}f|^2\Big)^{1/2}\right\|_p
 \left\|\Big(\sum_j |B_{j,0}g|^2\Big)^{1/2}\right\|_{p'} .
\]

In one coordinate randomize the wider cutoffs. For any finite sum
the symbol is
\[
 \sum_j\pm\chi(2^{-j}\xi)e^{2\pi i m_l2^{-j}\xi/L}.
\]
It has bounded $L^2$ operator norm by overlap and Plancherel.
The kernel $k$ and its derivative obey, for $r=0,1$,
\[
 |k^{(r)}(x)|\lesssim
 (1+|m_l|)^3\sum_j 2^{j(1+r)}(1+2^j|x|)^{-3}
 \lesssim (1+|m_l|)^3|x|^{-1-r}.
\]
Indeed the modulation translates a normalized Schwartz kernel by
$m_l/L$, and $1+|t|\le(1+|t+m_l/L|)(1+|m_l|/L)$.

Here are the needed one-dimensional operator bounds. Write $T$ for
convolution by $k$. For $f\in L^1$ and $\lambda>0$, on each maximal
dyadic interval $I$ with average of $|f|$ above $\lambda$ replace
$f$ by its mean. The resulting $g$ satisfies
$\|g\|_1\le\|f\|_1$ and $\|g\|_\infty\le2\lambda$ by the parent
bound and dyadic differentiation. The differences
$b_I=(f-g)\ind_I$ have zero integral, and the triples of the intervals
have total length at most $3\|f\|_1/\lambda$. With $c_I$ the center,
\[
 \int_{(3I)^c}|Tb_I(x)|\,dx
 \le \int_I|b_I(y)|\int_{(3I)^c}
     |k(x-y)-k(x-c_I)|\,dx\,dy
 \lesssim (1+|m_l|)^3\|b_I\|_1,
\]
by integrating the derivative estimate. Summing and using the
$L^2$ bound on $g$ gives weak type $(1,1)$ with constant
$W\lesssim(1+|m_l|)^3$ for $T$ and its adjoint. For any available
strong bound $B_q$ on $L^q$, split $f$ at height $\lambda$, using
weak type on the larger part at $\lambda/2$ and strong type on the
smaller part at $\lambda/2$. Integrating the two distribution bounds
against $p\lambda^{p-1}\,d\lambda$ gives
\[
 \|Tf\|_p^p\le p\left(\frac{2W}{p-1}
         +\frac{2^q B_q^q}{q-p}\right)\|f\|_p^p,
                      \qquad 1<p<q .
\]
First take $q=2$, $p=3/2$ and use duality for a strong $L^3$ bound.
Then take $q=3$, $1<p\le2$. Thus on both $L^p$ and $L^{p'}$
the cost is at most a fixed polynomial in $1+|m_l|$ times
$(p-1)^{-1}$. All estimates hold uniformly in the finite
choice of dyadic scales.

Randomize independently in each coordinate and iterate on slices.
For clarity, for scalars $b_j$ and independent signs $r_j$, the
second moment of $Z=\sum r_j b_j$ is $\sum |b_j|^2$ and its fourth
moment is at most three times the square of this sum by pairing
indices. H\"older gives $(\sum|b_j|^2)^{1/2}\le\sqrt3\,\mathbb E|Z|$.
The same inequality with constant $3^{d/2}$ holds for multi-indices
and products of signs, one independent sign sequence per coordinate.
Apply the one-variable estimate to an inner index, pass the
expectation outside the remaining $\ell^2$ norm by Minkowski,
and iterate. Applied pointwise to the rectangular pieces $B_{j,m}f$,
this gives, for $r=p,p'$ and a finite product of index intervals,
\[
 \left\|\Big(\sum_j |B_{j,m}f|^2\Big)^{1/2}\right\|_r
 \le 3^{d/2}\,\mathbb E\left\|\sum_j
         \Big(\prod_{l=1}^d r^{(l)}_{j_l}\Big)B_{j,m}f\right\|_r
 \lesssim (1+|m|)^{C_d}(p-1)^{-d}\|f\|_r .
\]
Indeed the sum inside the norm factors as the composition of
the $d$ one-variable randomized multipliers. In particular
the bounds are uniform on grids $\{-L_0,\ldots,L_0\}^d$, along
which we pass to the limit. For a smaller set of rectangles
one may enlarge to such a grid inside each square function.
Thus the two
square functions together cost $(p-1)^{-2d}$ up to polynomial
dependence on $m$.
The second square function in the pairing has modulation
index zero. Thus $N>C_d+d$ absorbs all modulation factors,
and duality gives
\[
 \|\mathcal F^{-1}(m_0\widehat f)\|_p
 \lesssim (p-1)^{-2d}\|f\|_p.
\]
For the one-index randomization, apply the sign
inequality pointwise to the tuple values $Q_\nu f$, and take
the expectation outside the $L^p$ norm by Minkowski. The uniform
multiplier bound gives \eqref{art:sq}. The rectangular sums can
first be truncated. For Schwartz inputs and test functions the
truncated symbols converge in the pairing by bounded overlap and
dominated convergence. For Schwartz $f$ the resulting $L^p$ operator
agrees with the $L^2$ multiplier by testing on Schwartz $g$.
Density gives the claimed $L^p$ bounds. To pass the multiplier estimate to the finite tuple sum on
$L^p\cap L^2$, first approximate there by Schwartz functions in
both norms (truncate in size and space, then smooth). Each
multiplier is bounded on $L^2$ as well, so the two limits agree
by uniqueness in measure on bounded sets. In particular the sign
estimate uses one independent sign per \emph{distinct} tuple.
The product signs were used only to estimate the two rectangular
square functions.

\smallskip\noindent\emph{Closing the norm estimate.}
Let $X$ be the $L^p$ operator norm of the ellipsoid maximal operator
for the current finite piece and all its scales, finite by summing
individual bounds. For each tuple $\nu$ write $I_\nu$ for the items
using it and let $M_\nu$ denote the ellipsoid maximal operator
on this sublist. By induction its norm is at most
$Y=C(p-1)^{-A'}$. The induction bounds the norm of each
$M_\nu$ in the current coordinates, even if the decompositions of
the sublists require different subsequent coordinate changes.
Indeed conjugating an averaging supremum by the same invertible
linear map on input and output cancels the two Jacobian factors.
Here is a direct vector estimate. Set
$G=(\sum_\nu|g_\nu|^2)^{1/2}$ and
$h_\nu=G(|g_\nu|/G)^{2/p}$, with value zero when $G=0$.
H\"older on each average gives
\[
 M_\nu g_\nu\le(M_{\rm ell}G)^{1-p/2}(M_\nu h_\nu)^{p/2}.
\]
Squaring before summation makes the first factor common to all
indices. For $p<2$ the resulting pointwise square function is
bounded by
\[
 (M_{\rm ell}G)^{1-p/2}
       \left(\sum_\nu (M_\nu h_\nu)^p\right)^{1/2}.
\]
Apply H\"older to its $p$th power with exponents
$1/(1-p/2)$ and $2/p$. Since $\sum_\nu h_\nu^p=G^p$,
we obtain
\[
 \left\|\Big(\sum_\nu |M_\nu g_\nu|^2\Big)^{1/2}\right\|_p
 \le \|M_{\rm ell}G\|_p^{1-p/2}
       \left(\sum_\nu\|M_\nu h_\nu\|_p^p\right)^{1/2}
 \le X^{1-p/2}Y^{p/2}\|G\|_p .
\]
At $p=2$ the first factor is omitted. For $HP$ the common
strong maximal majorant gives the same estimate with both $X$
and $Y$ replaced by $\|M_{\rm str}\|_{p\to p}$. This operator
is taken in the current coordinates, before any change at the
next depth.
For $g=|f|\in L^2\cap L^p$ the $L^2$ multipliers and their
bounded $L^p$ extensions agree by simultaneous approximation.
Since each $Q_i$ contains at most $2^{d^2}$ terms,
we have, for instance,
\[
 \sup_{i,s}|P_{i,s} Q_i g|
 \le 2^{d^2}\Big(\sum_\nu
       \sup_{i\in I_\nu,s}|P_{i,s}Q_\nu g|^2\Big)^{1/2}
 \lesssim\Big(\sum_\nu|M_\nu(Q_\nu g)|^2\Big)^{1/2}.
\]
Use the two vector estimates and \eqref{art:sq} in the splitting
of $P$ above. The splitting is an $L^2$ identity for each $i,s$,
hence holds off a common null set for the finite list and all
positive rational scales. In the preceding suprema we may take
only those scales. Indeed $s\mapsto P_{i,s}g(x)$ is continuous
by continuity of its dilated kernel in $L^{p'}$, also with $g$
replaced by $Q_\nu g$. For $HP$ the same argument uses its
dilated normalized Schwartz kernel. The $HP$ term costs $O(u^{-d})$, and $HPQ_i$
costs $O(u^{-3d})$, where $u=p-1$. The $PQ_i$ term costs
$O(u^{-2d}X^{1-p/2}Y^{p/2})$. Comparison with $M_{\rm ell}$ gives
\[
 X\le C u^{-2d}\big(u^{-d}+X^{1-p/2}Y^{p/2}\big).
\]
If the first term dominates then $X\lesssim u^{-3d}$.
Otherwise $X^{p/2}\lesssim u^{-2d}Y^{p/2}$ and
$X\lesssim u^{-4d/p}Y$, uniformly since $2/p\le2$. Starting at $A_0=d$ we may
therefore use $A_D=A_{D-1}+4d$ independently of list size. For an arbitrary family, at each positive rational level
the open union of witnesses has a countable subcover. Combining
these lists and using monotone convergence proves the same norm
bound for the full supremum. For $2<p<\infty$ apply Jensen's inequality to
$|f|^{p/2}$ and use the $L^2$ bound. The $L^\infty$ bound
is immediate. Finally use Chebyshev at
$p=1+1/(1+\log t)$ and $t^p\le e t$ to obtain the estimate for
$\Phi_{\rm ell}$. Here the extra factor $u^{-Au}$ after taking
the $p$th power is bounded by $e^{A/e}$.
\end{proof}

\subsection{From convex sets to ellipsoids}
For every $R\in\B$ there is a center $p$ and an invertible $T$
with
\begin{equation}\label{sand}
 p+TB_d\subset R\subset p+C_0TB_d,\qquad C_0=3d(d+1).
\end{equation}
Choose a simplex in $R$ with volume greater than half
the supremum of such volumes, possible by boundedness and openness.
Normalize its vertices to $0,e_1,\ldots,e_d$ by an affine map.
Replacing $e_j$ by $x\in R$ changes its volume by the factor
$|x_j|$, so $R\subset(-2,2)^d$ in these coordinates. The simplex
contains the ball of radius $1/((d+1)\sqrt d)$ centered at its
barycenter and $R$ lies in the concentric ball of radius $3\sqrt d$.
Undoing the normalization yields concentric inner and outer
ellipsoids of ratio $3d(d+1)$.

For any choice in \eqref{sand}, the one-level test gives uniform
depth of the ellipsoids by Theorem~\ref{artgeo:depth}, applied to
the outer ellipsoids. Conversely, uniform depth gives
\eqref{polynorm} and the first part of \eqref{polyhalo}, since
$M_\B\le C_0^d M_{\rm ell}$. This proves the claimed geometric
characterization. The constant $A=d(4D+1)$ suffices at depth $D$.

\subsection*{One-sided approximation of positive averages}
There is a useful consequence of \eqref{sand} in which the
approximating sets need not be convex. Fix $0<\epsilon<1/2$. For
each $R\in\B$ write $R_\pm=p+(1\pm\epsilon)(R-p)$ with its
center from \eqref{sand}. Choose a measurable weight $w_R$ and
a bounded open observer set $O_R$ such that
\[
 R_-\subset O_R\subset R_+,\qquad
 \ind_{R_-}\le w_R\le\ind_{O_R}\quad\text{a.e.}
\]
Use all translates and positive dilates of each pair, transporting
the weight by composition with the inverse map. At every observer
in the transported open set use $\int |f|w/\int w$ for the
transported weight $w$. Write $M_\epsilon,C_\epsilon$ for the
supremum and indicator constant with this rule. Strict superlevels
are open. Put $\lambda=((1-\epsilon)/(1+\epsilon))^d$. Then
\[
 \lambda M_\B f\le M_\epsilon f\le\lambda^{-1}M_\B f,\qquad
 C_\B(\alpha/\lambda)\le C_\epsilon(\alpha)\le C_\B(\lambda\alpha),
\]
where the left halo bound requires $\alpha<\lambda$.
Indeed the right comparison uses $R_+$ and the lower mass
$|R_-|$. For the left one dilate the pair about $p$ by
$(1-\epsilon)^{-1}$. Its observer set contains $R$, its weight
is one a.e.\ there and its total mass is at most $|R|/\lambda$.
Both arguments apply to each witness separately.

Here are three independent choices. In coordinates where
$A=T^{-1}(R-p)$ contains $B_d$, take closed dyadic cells of
diameter less than $\epsilon$ at one common generation. Use the
interior of the union of cells contained in $A$ for the inner set
and the interior of the union of cells meeting $A$ in positive
volume for the outer set. Every cell touching $(1-\epsilon)A$
lies in $A$, by $(1-\epsilon)A+\epsilon B_d\subset A$. All
cells touching a point of $A$ have positive intersection by
openness, and all selected cells lie in
$A+\epsilon B_d\subset(1+\epsilon)A$. These observations give the
required inclusions even at grid faces. Take the indicator of
either set with that set as observer set, or weight every outer
cell by $|A\cap Q|/|Q|$ with the outer set as observer set.
Values on grid faces are immaterial. Transport back by $p+T$.

Whenever $C_\B$ is finite throughout $(0,1)$, each choice alone
recovers $C_\B$ with error $O(\epsilon)$ on compact subintervals,
by Proposition~\ref{art:inc} below. In particular the power bound
\eqref{solbound}, once established, gives
$0\le C_\epsilon(1-\delta)-1\lesssim\delta^b$ for
$0<\epsilon\le\delta$ and small $\delta$, since
$1-\lambda(1-\delta)\lesssim_d\delta$ and testing an observer
set itself gives the lower bound. This comparison concerns
positive averages and uses their monotonicity in the integrand.

\smallskip\noindent\emph{Relative error at the endpoint.}
Put $D(\alpha)=1-1/C_\B(\alpha)$ and similarly $D_\epsilon$.
Under the same finiteness hypothesis, for $0<\alpha<\lambda$,
\[
 \frac{1-\alpha/\lambda}{1-\alpha}
 \le \frac{D_\epsilon(\alpha)}{D(\alpha)}
 \le \frac{1-\lambda\alpha}{1-\alpha}.
\]
Indeed $C_\B(\alpha)\ge1/\alpha$ by testing on part of one
member. Proposition~\ref{art:inc} with $s=1/u$, $t=1/v$ gives
$D(u)-D(v)\le (v-u)D(u)/(1-u)$ for $0<u<v<1$.
Thus $D(u)/(1-u)$ is nondecreasing. Apply this on both sides
of the comparison of halo constants. In particular, as
$\delta\downarrow0$, for $0<\epsilon\le\delta/(4d)$ we have
\[
 \frac{C_\epsilon(1-\delta)-1}{C_\B(1-\delta)-1}
       =1+O_d(\epsilon/\delta).
\]
In fact $1-\lambda\le2d\epsilon$, and the excess is $D/(1-D)$
with $D,D_\epsilon\to0$ by \eqref{solbound} and the comparison.
Hence $\epsilon=o(\delta)$ preserves even a leading constant.

The order $\epsilon/\delta$ is attained for fractional cell
averages on the line. Normalize the intervals using
$A=(-4/3,4/3)$, let $h=2^{-j}$ and set $\epsilon=2h\le\delta<1/4$.
Each extreme outer cell has occupancy $\beta\in\{1/3,2/3\}$
and relative length $r=h/(2h\lceil4/(3h)\rceil)\asymp h$.
All intervening cells have weight one. Write $q=r(1-\beta)$
and $\alpha=1-\delta$. For $E=(0,1)$ take observer intervals
$(0,L)$ and $(1-L,1)$ with
\[
 \frac1{1-r}<L<\frac1{\alpha-(2\alpha-1)q}.
\]
This range is nonempty since $r<\delta$ and lies below $2$.
One extreme cell is inside $E$ and the other outside, up to
endpoints. The weighted average is $(1-qL)/(L(1-2q))>\alpha$.
Taking the limit of the union length $2L-1$ gives
\[
 C_\epsilon(\alpha)\ge\frac{2}{\alpha-(2\alpha-1)q}-1
       \ge C_\B(\alpha)+c\epsilon
\]
for an absolute $c>0$, since $C_\B(\alpha)=2/\alpha-1$ as
verified in Section~\ref{sec:inc}. Since $C_\B(\alpha)-1=2\delta/\alpha$, the relative error
is at least a constant times $\epsilon/\delta$.

\subsection*{Differentiation and the reverse implication}
Boundedness on one $L^p$ implies the test by Chebyshev. To pass
from the strong bounds to differentiation, restrict a locally
$L^p$ input to a slightly larger cube and approximate it in $L^p$
by a continuous function $g$. The limsup of the mean oscillation
on the smaller cube is at most $M_\B(f-g)(x)+|f(x)-g(x)|$.
For $1<p<\infty$ the outer measure of its superlevel at any
$\lambda>0$ is thus bounded by $C_p\lambda^{-p}\|f-g\|_p^p$,
which can be made arbitrarily small. Countably
many cubes suffice, and locally bounded inputs are covered as well.

We include the reverse density argument for the Busemann--Feller
criterion \cite{BusemannFeller1934}. If $C_\B(\alpha)=\infty$, take
a finite list of witnesses for an indicator, with input restricted
to their union and of arbitrarily small relative measure $\rho$.
Shrink and translate this configuration into the open unit cube,
with union of measure $u$. For $\eta>0$ small, take
$N=\lceil u^{-1}\log(2/\eta)\rceil$ independent uniform translates
modulo one. The expected missed fraction is $(1-u)^N\le\eta/2$,
so there is a choice missing at most $\eta$. Extend the inputs
periodically, take their union and shrink the period to $1/L$
for a large integer $L$. Every translated witness crossing a
period boundary is still a Euclidean homothet. On restricting
the input to $(-1,2)^d$ all witnesses meeting the unit cube
persist for $L>\sqrt d$. The total input costs at most
$3^dNu\rho$. At stage $j\ge1$ take $\eta=2^{-j}$, diameters
below $2^{-j}$ and $\rho$ so small that this cost is below
$2^{-j-2}$, using $Nu\le1+\log(2/\eta)$. The union of these inputs
has volume at most $1/4$, but has upper derivative at least
$\alpha$ almost everywhere in the unit cube by summability of the
missed volumes. This contradicts density.

Corollary~\ref{artgeo:cores24} also gives the $L^p$ estimates
of Theorem~\ref{art:analytic}
for an invariant family of open sets satisfying its hypotheses
with common $\eta$ for all members. Indeed $M_\B\le
(K^d/\eta)M_{\rm ell}$ by the containment proved there.

For the formulation allowing nonopen convex members of positive
finite volume, each member contains an open ball by affine independence
and is bounded since cones over a ball with arbitrarily distant
vertices would have unbounded volume. Contracting its closure
strictly toward an interior point gives a subset of the interior,
so the boundary is null by passage to the limit in volume.
The interior thus gives the same average. Conversely, a slight
enlargement of the interior about that point contains every original
observer and preserves any strict test for a locally integrable input.
Invariance permits this enlargement. The two maximal functions
agree. The density property passes to the interiors simply
by using only interior observers, since every interior average is
the original average. For the converse on indicators one may
enlarge the interior by a factor $1+\eta$ with $\eta\downarrow0$.
The change of average is bounded by $1-(1+\eta)^{-d}$ and the
enlarged diameters still tend to zero.

For completeness, if $\Phi(t)\lesssim t$ even the weak $(1,1)$
bound follows, without convexity. On a finite list of witnesses
for a bounded input $g\ge0$ at level one, choose $T>\|g\|_\infty+1$.
Partition their union by membership in the witnesses. On every
atom of positive measure choose a subset of relative measure
equal to the atom average of $g/T$. This indicator activates
all witnesses at $1/T$ with total input measure at most $\int g/T$.
Apply the linear test, exhaust and truncate. This gives the $p=1$
case of the power implication by the same local approximation argument.

\begin{proposition}\label{art:submult}
Under the first condition of Theorem~\ref{main},
$\Phi(st)\lesssim\Phi(s)\Phi(t)$ for $s,t>1$. In particular
$\Phi$ is doubling.
\end{proposition}
\begin{proof}
Here and below use subscripts to distinguish the halos of
different families. Take the orbits $\mathcal P$ of the parallelepipeds
$P=p+C_0T(-1,1)^d$ from \eqref{sand}. Since
$R\subset P\subset p+C_0\sqrt d\,(R-p)$, the two maximal operators
are pointwise comparable by invariance and volume comparison.
In particular $\Phi_{\mathcal P}$ is finite on $(1,\infty)$ by
\eqref{polynorm}. Write
$H_v(E)=\{M_{\mathcal P}\ind_E>1/v\}$. For a witness $P$ of
$H_{st}(E)$ with average at most $a=1/(2^dt)$, subdivide dyadically
in its own coordinates. The maximal subcells $Q$ with average
above $a$ cover $E\cap P$ up to null sets by differentiation
in those coordinates. Each parent has average at most $a$, so
$|E\cap Q|\le |Q|/t$. Their interiors are disjoint members of
$\mathcal P$ in $H_{2^dt}(E)$, whence
\[
 |P\cap H_{2^dt}(E)|\ge\sum_Q|Q|
          \ge t|E\cap P|>|P|/s .
\]
If the average on $P$ exceeds $a$, all of $P$ lies in $H_{2^dt}(E)$.
Hence $H_{st}(E)\subset H_s(H_{2^dt}(E))$ and
$\Phi_{\mathcal P}(st)\le\Phi_{\mathcal P}(s)\Phi_{\mathcal P}(2^dt)$.
Setting $t=2$ bounds $\Phi_{\mathcal P}(2s)$
by $\Phi_{\mathcal P}(2^{d+1})\Phi_{\mathcal P}(s)$ for $s>1$.
For $1/2<s\le1$ the ratio is at most $2\Phi_{\mathcal P}(2)$,
and for $s\le1/2$ it is two. This proves doubling.
Iterating it $d$ times absorbs the factor $2^d$ in the argument
of $\Phi_{\mathcal P}$, proving submultiplicativity up to constants.
With a common comparison constant $C\ge1$ we have
$\Phi(t)\le\Phi_{\mathcal P}(Ct)$ and
$\Phi_{\mathcal P}(t/C)\le\Phi(t)$ for $t>C$. Doubling of
$\Phi_{\mathcal P}$ and the lower bound one on bounded ranges now
give $\Phi\asymp\Phi_{\mathcal P}$, which transfers the conclusion.
\end{proof}

\section{A power estimate at level one}\label{artnear:sec}

\begin{theorem}\label{artnear:main}
Let $\B$ be a homothecy-invariant convex density basis in $\R^d$.
There are $b>0$ and $C<\infty$ such that
\[
  0\le C_{\B}(1-\delta)-1\le C\delta^b
                    \qquad(0<\delta<1/2).
\]
More generally, suppose a family $\B=\{R_i\}$ of open convex regions has
$p_i+T_i B_d\subset R_i\subset p_i+C_0T_i B_d$ with fixed $C_0$
and the ellipsoids $T_i B_d$ have uniform depth $D$. Take the supremum
over the indicated regions, with empty supremum zero. Writing
$\Lambda(u)=1+\log(1/u)$ for $0<u<1$, there is
a finite $N$ such that, for $0<\delta<1/2$ and $0<|E|<\infty$,
\[
 |\{M_\B\ind_E>1-\delta\}\setminus E|\le
 C\delta^{\beta_D}\Lambda(\delta)^N|E|,\qquad
 \beta_D=\frac1{d(d^2+1)^D}.
\]
Here $C,N$ depend only on $d,C_0$ and the uniform depth data.
More precisely, put $J=d^2+1$, $\sigma=\ind_{\{d=2\}}$ and
$A_j=d(4j+1)$. One may take $N=N_D$ given by
\[
 N_0=0,\qquad
 N_j=\frac{N_{j-1}+A_{j-1}+d-1+\sigma}{J}\quad(j\ge1).
\]
Thus any positive exponent strictly below $\beta_D$
is available without the logarithmic factor, with a constant
that may depend on the chosen exponent.
\end{theorem}

The proof compares a probability measure inside each witness with the
product of its block marginals. The two Fourier transforms agree on
each block axis. This permits a power saving near the axes and leaves
a collection of wider frequency sectors to which the induction applies.
For these sectors we estimate the full density in ellipsoid
coordinates. Two further savings come from the dependence of
the pairwise ratios and the smaller depth of the family actually
needed on each sector.

\begin{proof}
Write $f=\ind_E$, $0<|E|<\infty$. By exhaustion of open unions it
suffices to bound $|(\bigcup_iR_i)\setminus E|/|E|$ for finite lists
of witnesses with $|R_i\setminus E|<\delta|R_i|$. In the invariant
case use the simplex normalization \eqref{sand}. Theorem~\ref{artgeo:depth}
applies to the outer ellipsoids and hence to the inner ones by
rescaling. We prove the more general estimate by induction on $D$.
Choose rounded decompositions once, and keep the bounds at all
descendant nodes. At a node of depth $D$ we use $N_D$,
starting at depth zero with no logarithmic factor.
We may work separately on each of the boundedly many pieces in its
common coordinates, since an invertible linear map preserves all
volume ratios. Write $B=B_d$. Put
$T_i=K_iW_i$ with $K_i=\operatorname{diag}(L_{i,S} I_S)$ and dyadic
lengths. Each block of rows $W_{i,S}$ has its $|S|$ singular values
in a fixed compact subinterval of $(0,\infty)$.

We use the strong maximal estimate
\[
 |\{M_{\rm str}\ind_E>1-u\}\setminus E|\lesssim_d u^{1/d}|E|
\]
in any fixed frame for small $u$. On a line the two one-sided
rising sun estimates give excess at most $2v|E|/(1-v)$ at level
$1-v$. Iterate the corresponding one-coordinate halos with $v=u^{1/d}$.
Indeed, an average of $0\le g\le1$ above $1-v^k$, $k\ge2$, forces a
fraction greater than $1-v$ where $g>1-v^{k-1}$. Apply this
to the $(k-1)$-dimensional section averages of a $k$-rectangle,
then use induction on the good sections. More explicitly, on almost every good section almost every
point of its base rectangle belongs to the first $k-1$ iterated
halos. Fubini reverses these quantifiers. Almost every point of the
base then sees a fraction greater than $1-v$ in the last interval,
so that the last one-coordinate halo covers almost all the
rectangle. Borel representatives may be used throughout, taking
rational endpoints for slice suprema. A countable subcover suffices. Each
one-coordinate halo contains its input up to a null set and has
measure at most $(1+v)/(1-v)$ times the input measure by slicing.
The resulting bound for the iterated halo is $((1+v)/(1-v))^d|E|$.

\smallskip\noindent\emph{Marginal comparison.}
Fix $x\in R_i\setminus E$, suppress $i$ and write
$a=T^{-1}(p_i-x)$, so $|a|\le C_0$. Fix a smooth probability
density $\rho$ supported in $B$ and bounded below on $B/2$.
For $0<\epsilon<1/4$ let $\mu$ be the distribution of
$z=sW(a+u)$ for independent $s$ uniform on $[\epsilon,1]$ and $u$
of density $\rho$. Let $\pi$ be the product of the block marginals
of $\mu$. Use $P$ and $A$ for the averages with these two laws,
evaluated by integrating $g(x+Kz)$. When acting on functions we
freeze $a$ and all matrix parameters. Convexity places the first
law in $R_i$ in physical space. For $d\ge2$ its density is at most
\[
 \frac{C}{|\det T|}\int_\epsilon^1 s^{-d}\,ds
       \le C'\frac{\epsilon^{1-d}}{|R_i|},
\]
since conditionally on $s$ the physical linear part is $sT$ and
$|R_i|\le C_0^d |\det T|\,|B|$. Thus for $d\ge2$
\[
                 Pf(x)\ge1-C\delta\epsilon^{1-d}\ge1-\epsilon
\]
provided $\delta\le c\epsilon^d$. The one-block argument below,
which includes $d=1$, does not require this density estimate.

On a block $S$ of size $m$, put $w=W_Sa$. The density of $W_Su$
is bounded above and is bounded below by a positive constant on a
fixed ball of radius $r>0$ about zero. Indeed, if $U$ is the
restriction of $W_S$ to $(\ker W_S)^\perp$, then the density at
$z$ equals $|\det U|^{-1}\int_{\ker W_S}\rho(U^{-1}z+v)\,dv$.
The singular value bounds control the determinant and inverse.
For small $|z|$ restrict to $|v|<1/4$ to get the lower bound,
interpreting the integral as evaluation for a zero-dimensional kernel.
The marginal density is at most $C\epsilon^{-m}$ and is at least
$c\tau^{1-m}\ge c$ on
\[
 \tau(w+(r/2)B_m),\qquad \epsilon\le\tau\le 1/2,
\]
where $B_m$ is the unit ball in $\R^m$. Indeed if $q_S$ is the
density of $W_Su$, the density at $z_S$ is
\[
 \frac1{1-\epsilon}\int_\epsilon^1 s^{-m}q_S(z_S/s-w)\,ds .
\]
On the indicated ball integrate over $\tau\le s\le(1+c_1)\tau$,
taking $c_1>0$ small in terms of $r$ and the bound on $|w|$.
Choose linearly independent $v_1,\ldots,v_m$ in $w+(r/2)B_m$.
A finite collection of frames suffices. For each $w$ these vectors
can be chosen successively outside the span of the previous ones
because their allowed set is open. Each choice works on an open
neighborhood of its center $w$. Extract a finite subcover of a
compact ball containing all possible centers. The absolute determinants of these frames are
bounded below uniformly. On the box $\sum_j t_jv_j$ with
$0<t_j<1/(2m)$ take $\tau=\sum_j t_j$. The marginal lower bound holds
except in a corner of relative volume $O(\epsilon^m)$.
Taking products gives a box $V$ of volume bounded below, with
vertex zero, on which $\pi$ has density bounded below outside a
relative $O(\epsilon)$ exception. The transformation $K$ preserves
the directions of each product frame. Consequently
\[
 \frac{|(x+KV)\setminus E|}{|KV|}
      \lesssim \epsilon+\int (1-f(x+Kz))\,d\pi(z)
      =\epsilon+1-Af(x).
\]
If $Af(x)\ge1-4\epsilon$, enlarge the box slightly to include its
vertex. An enlargement by the factor $1+\epsilon$ about its center adds
only $O_d(\epsilon)$ in relative volume. Hence $x$ lies in a strong
halo of $E$ at level $1-C\epsilon$ in one of finitely many frames,
with $C$ slightly increased for strictness. Such points outside $E$ cost
$O(\epsilon^{1/d})|E|$.

In the one-block case $x+KV$ itself is contained in $R_i$.
Indeed $V\subset\bigcup_{0<\tau<1/2}\tau(w+(r/2)B)$,
$w=Wa$ and $(r/2)B\subset WB$. Convexity gives the containment,
and $|KV|\gtrsim|R_i|$ by the fixed lower volume of $V$ and the
upper bound on $|\det W|$. The relative defect is thus $O(\delta)$,
so enlargement by $1+\delta$ about the box center and the strong
estimate give $b_0=1/d$.
This also treats any one-block piece at positive depth.

\smallskip\noindent\emph{Cancellation near a block axis.}
Suppose there are at least two blocks. In the variable $\zeta=K\xi$
the multiplier of $P-A$ is
\[
        \Delta(\zeta)=\int e^{2\pi i z\cdot\zeta}\,d(\mu-\pi)(z).
\]
It vanishes on every block axis. Set $\kappa=\epsilon^{d+4}$,
and take a smooth cutoff $\chi$ equal to one on the unit ball and
zero outside the ball of radius two in the relevant dimension. Let
$U$ have multiplier
\[
 \Delta(\zeta)\sum_S \chi\left(\frac{\zeta_{S^c}}{\kappa|\zeta_S|}\right).
\]
Here and below values on null frequency planes are immaterial.
We claim, uniformly in the frozen parameters,
\begin{equation}\label{artnear:small}
 \|U\|_{\infty\to\infty}\lesssim\epsilon^2,\qquad
 |Ug(x)|\lesssim \epsilon^{1-d}M_{\rm str}g(y)
                              \quad(y\in R_i).
\end{equation}
On the support of the $S$ cutoff, the block bounds give
\[
 |W^{\mathsf t}\zeta|
 \ \ge\ c|\zeta_S|-\|W\|\,|\zeta_{S^c}|
 \ \ge\ (c-2\kappa\|W\|)|\zeta_S|\gtrsim |\zeta|
\]
for small $\epsilon$. Every fixed derivative of $\Delta$ is bounded there by
$C_N(1+\epsilon|\zeta|)^{-N}$ for arbitrary $N$. For $\mu$ this
follows from the Schwartz decay of $\widehat\rho$ and its derivatives
at $sW^{\mathsf t}\zeta$, up to sign. For $\pi$ use the $S$ factor
at $sW_S^{\mathsf t}\zeta_S$ and bounded moments of the other factors.

Insert a smooth dyadic partition $|\zeta_S|\asymp h$. In variables
$\zeta_S=h u$, $\zeta_{S^c}=\kappa h v$, the localized symbol has
fixed compact support and derivatives through order $l=d+1$ bounded by
\[
       a_h=C_N\kappa h(1+h)^l(1+\epsilon h)^{-N}.
\]
For the latter estimate use
\[
 \Delta(hu,\kappa h v)
   =\kappa h\int_0^1 v\cdot\nabla_{S^c}\Delta(hu,t\kappa h v)\,dt .
\]
The segment stays in the cone, and the rescaled cutoffs have uniformly
bounded derivatives since $|u|\asymp1$.
Integration by parts bounds the kernel by
$C a_h|\det L|^{-1}(1+|L^{-1}z|)^{-l}$ in physical displacement $z$,
where $L$ equals $K/h$ on $S$ and $K/(\kappa h)$ elsewhere.
For $j=0,l$ choose $N>2l+2$ in the decay estimate (independently
of the logarithmic exponent). Summing over dyadic $h$ first
below $1$, then up to $1/\epsilon$ and then above it gives
\[
 \sum_h a_h(1+h)^j\lesssim
 \kappa\big(1+\epsilon^{-l-j-1}\big).
\]
In particular $\sum_h a_h\lesssim\epsilon^2$ since
$\kappa\epsilon^{-l-1}=\epsilon^2$.
For $y\in R_i$ we have $|L^{-1}(x-y)|\lesssim h$ since
$|K^{-1}(x-y)|\lesssim1$. Moving the majorant to $y$ costs at most
$C(1+h)^l$. Its convolution there is bounded by the strong maximal
function times this factor and $C a_h$, by summing over doubled boxes.
For $j=l$ the bound is $O(\kappa\epsilon^{-2l-1})=O(\epsilon^{1-d})$.
This proves \eqref{artnear:small}. The same bounds hold with the sum of absolute kernel majorants in
place of the absolute kernel. The kernel series converges in $L^1$, and for fixed $i,\epsilon$
also in $L^2$ by Plancherel, bounded overlap of the annuli
and cone decay. In particular its absolute majorant can be used
on any chosen representative of an $L^2$ input. For fixed
parameters the sum of majorants belongs to $L^2$ as well,
since the $h$th norm is bounded by $C a_h|\det L|^{-1/2}$,
summable by the same dyadic estimates taking $N$ large.

\smallskip\noindent\emph{Wider sectors and induction.}
Order the blocks and take one ordering for each distinct pair.
Let $Q_i$ be the Fourier projection onto the union over such pairs of
\[
 \kappa/(2d)\le 2^k|\xi_S|/|\xi_J|\le 2d/\kappa,
 \qquad 2^k=L_{i,S}/L_{i,J}.
\]
Off the null frequency planes and outside the union, every other
block of $K\xi$ has size at most $\kappa/(2d)$ times that of the
largest block. The norm of all smaller blocks taken together is
thus at most $\kappa$ times the largest size. The cutoff for the
largest block equals one, and all the others vanish. Hence
\[
                    P-A=U+(P-A-U)Q_i.
\]
With the parameters frozen this holds pointwise on $L^2$ inputs.
Indeed the kernels of $P,A$ are bounded and compactly supported and
the multiplier of $U$ belongs to $L^2$ by the cone decay. All the
convolutions therefore have continuous representatives. This
can also be seen directly by multiplying the symbol identity by
$\widehat g$ for $g\in L^2$. Each term is integrable by
Cauchy--Schwarz, since the symbols of $P,A,U$ are in $L^2$ and
the projection symbol is bounded. Fourier inversion therefore
gives equality everywhere for the continuous representatives.
Only after this identity is proved for every frozen $a$ do we
choose $a=T^{-1}(p_i-x)$ at the observer.

There is a second order of choices to keep track of. The
projection $Q_i$ depends on the length ratios alone. In particular
neither the projection nor any of its intersections below depends
on $a$ or on the observer used to detect the difference $P-A$.
For an input $f$ all projected functions can therefore be formed
once, before choosing a point of any witness. We shall estimate
their averages at every point $y$ of the witness with the original
$x$ still fixed. This permits one to apply the preceding depth
bound to a family of whole regions.

Expand $Q_i$ by inclusion and exclusion, writing $Q_\nu$ for the
projection onto an intersection indexed by a nonempty set of pairs
and a tuple of octaves. Each tuple is counted once over the whole
piece, regardless of how many $i$ use it. At almost every frequency
each pair allows $O(\Lambda(\epsilon))$ octaves. For a fixed set
of pairs form the graph with blocks as vertices and those pairs as
edges. Choose a spanning tree of each connected component. The
octaves on these trees determine every other octave of the tuple.
Indeed all lengths are powers of two, so edge labels are exact
differences of integer logarithms and add with signs along paths.
There are at most $d-1$ tree edges and boundedly many graphs.
In detail, at a fixed frequency off the coordinate planes,
an admissible edge label $k$ differs from
$\log_2(|\xi_J|/|\xi_S|)$ by at most $\log_2(2d/\kappa)$.
The choice of tree may be fixed for each graph before inspecting
the frequency. The number of possible labels on its forest is
therefore at most $(1+2\log_2(2d/\kappa))^{d-1}$. Only tuples
actually realized by a single index $i$ are used, so the path
identities apply to every counted tuple. Plancherel therefore gives
\[
       \sum_\nu\|Q_\nu f\|_2^2
       \lesssim \Lambda(\epsilon)^{d-1}\|f\|_2^2 .
\]
Write $I_\nu$ for the sublist of all indices using the tuple and
$M_{{\rm ell},\nu}$ for the uncentered maximal operator over all
translates and dilates of their ellipsoids. This sublist has depth
at most $D-1$ by fixing just one pair and its octave. We keep this
restriction even in the estimate used to locate a witness.

For each $i\in I_\nu$, $y\in R_i$, $g\in L^2$ and $3/2\le q<2$,
\begin{equation}\label{artnear:local26}
 |(P-A-U)g(x)|^q\lesssim \epsilon^{q-d}\Lambda(\epsilon)^\sigma
          \big(M_{{\rm ell},\nu}(|g|^q)(y)+M_{\rm str}(|g|^q)(y)\big).
\end{equation}
All constants are uniform in $q$. To prove this, put $q'=q/(q-1)$,
so $2<q'\le3$. For $P$ use displacement $Tu$ and for a block
marginal use its normalized displacement $u$ in the block. In
dimension $m=d$ for the first law or $m=|S|$ for a marginal, the
density $k_m$ with respect to $du$ is bounded by
\[
 C\int_\epsilon^1 s^{-m}\ind_{\{|u|\le Cs\}}\,ds
 \ \lesssim\ \ind_{\{|u|\le C\}}
 \begin{cases}
  1+\log^+(1/|u|), &m=1,\\
  (\epsilon+|u|)^{1-m}, &m\ge2 .
 \end{cases}
\]
For the full law the displacement before multiplication by $T$
is $s(a+u_0)$ where $u_0$ has density $\rho$. In particular its
conditional density is $s^{-d}\rho(u/s-a)$, uniformly in the
conditioning of $T$. A marginal uses $sW_S(a+u_0)$ and the
bounded density established above. Both unscaled densities
are supported on a fixed ball. Thus
$\|k_1\|_{q'}^q\lesssim1$, and for $m\ge2$
\[
 \|k_m\|_{q'}^q\lesssim
       \epsilon^{q-m}\Lambda(\epsilon)^{\ind_{\{m=2\}}}.
\]
To see the uniformity, set $b=m-(m-1)q'$. The integral of
$k_m^{q'}$ for $|u|\le\epsilon$ is $O(\epsilon^b)$, and outside
it is bounded by $C\int_\epsilon^C t^b\,dt/t$. Here $b\le-1$
if $m\ge3$ and $b\le0$ if $m=2$. In the latter case bound
$t^b$ by $\epsilon^b$ throughout the integral. This costs
$O(\Lambda(\epsilon))$ uniformly even when $b$ approaches zero.
For $m\ge3$ the bound is $\epsilon^b/|b|\le\epsilon^b$.
Raise to the power $q/q'=q-1\le1$ and use $(q-1)b=q-m$.

For $P$, H\"older in $u$ now gives
\[
 |Pg(x)|^q\lesssim \epsilon^{q-d}\Lambda(\epsilon)^\sigma
                       \avg_{D_i}|g|^q,\qquad D_i=p_i+C_0T_iB .
\]
Indeed the support in physical space lies in $R_i\subset D_i$
and $|D_i|/|\det T_i|$ is constant. This average is controlled by
$M_{{\rm ell},\nu}(|g|^q)(y)$. For $A$, multiply the block estimates.
By Fubini the $q$th power of the $L^{q'}$ norm of the product
density is exactly the product of the corresponding powers for
its factors. If all blocks are singletons this is bounded. Otherwise
the total exponent of $\epsilon$ is
$\sum_S\min(q,|S|)-d\ge q+1-d$, since there are at least two
blocks and one has size at least two. This extra power absorbs
$\Lambda(\epsilon)^d$. The support in physical space lies in a box
$x+K[-C,C]^d$ containing $R_i$ for a fixed large $C$. H\"older in
the product coordinates thus gives
$|Ag(x)|^q\lesssim\epsilon^{q-d}M_{\rm str}(|g|^q)(y)$.
For $U$ use the sum of the absolute kernel majorants from
\eqref{artnear:small}. Its mass is $O(\epsilon^2)$ and its
convolution with $|g|^q$ at $x$ is at most
$C\epsilon^{1-d}M_{\rm str}(|g|^q)(y)$. H\"older multiplies this
last bound by at most $C\epsilon^{2(q-1)}$. Since
$2(q-1)+1-d\ge q-d$, this proves \eqref{artnear:local26}.

At each remaining point $Pf(x)-Af(x)>3\epsilon$, whereas
$|Uf(x)|\le\epsilon$ for sufficiently small $\epsilon$. Thus one
tuple $\nu$ used by $i$ satisfies
$|(P-A-U)Q_\nu f(x)|>2^{1-d^2}\epsilon$.
Here $g=Q_\nu f$ belongs to $L^2$, and $|g|^q\in L^{2/q}$.
The bounds in \eqref{artnear:local26} use actual averages
on sets containing $y$,
so they hold for every $y\in R_i$ with no exceptional set.
The same tuple works for all $y$, and thus
the \emph{entire} witness $R_i$ is contained in
\[
 H_\nu=\{M_{{\rm ell},\nu}(|Q_\nu f|^q)+M_{\rm str}(|Q_\nu f|^q)>
                         c\epsilon^d\Lambda(\epsilon)^{-\sigma}\}.
\]
Set $p=1+1/\Lambda(\epsilon)$, $q=2/p$, taking $\epsilon$ small
enough that $q\ge3/2$. Write $B_D=A_{D-1}+d-1+\sigma$.
Chebyshev's inequality, Theorem~\ref{art:analytic} at depth $D-1$
and the preceding overlap bound give
\[
 \begin{aligned}
 \sum_\nu |H_\nu|
 &\lesssim \epsilon^{-dp}\Lambda(\epsilon)^{p(A_{D-1}+\sigma)}
                      \sum_\nu\|Q_\nu f\|_2^2\\
 &\lesssim \epsilon^{-d}\Lambda(\epsilon)^{B_D} |E|.
 \end{aligned}
\]
Here both maximal operators have norm
$O(\Lambda(\epsilon)^{A_{D-1}})$ on $L^p$, since
$A_{D-1}\ge d$, and
$\||Q_\nu f|^q\|_p^p=\|Q_\nu f\|_2^2$ by $pq=2$.
The extra powers are uniformly bounded since $\epsilon^{-d(p-1)}\le e^d$ and
$\Lambda(\epsilon)^{p-1}\le e^{1/e}$. For each tuple take only
those witnesses in $I_\nu$ that are contained in $H_\nu$.
The witnesses have the same density for $E\cap H_\nu$
as for $E$. Every point left by the product comparison belongs to
one such sublist union. Thus we may sum bounds on those unions,
without selecting a measurable map from points to tuples.
Induction with input $E\cap H_\nu$ bounds their union outside $E$ by
$C\delta^{\beta_{D-1}}\Lambda(\delta)^{N_{D-1}}|E\cap H_\nu|$.
The uniform depth hypothesis for this induction concerns only the
ellipsoids in the sublist. No invariance of the selected regions
is needed. In fact on this sublist
$(\bigcup_i R_i)\setminus E=(\bigcup_iR_i)\setminus(E\cap H_\nu)$.
If the sublist is nonempty, $|E\cap H_\nu|>0$ by strict success. Since $\sum_\nu|E\cap H_\nu|\le\sum_\nu|H_\nu|$,
summation over tuples and pieces bounds the relative excess by
\[
 C\epsilon^{1/d}+C\epsilon^{-d}\Lambda(\epsilon)^{B_D}
                          \delta^{\beta_{D-1}}\Lambda(\delta)^{N_{D-1}}.
\]
Set $\epsilon=(\delta^{\beta_{D-1}}
                    \Lambda(\delta)^{B_D+N_{D-1}})^{d/J}$.
For small $\delta$ this tends to zero, satisfies
$\delta=o(\epsilon^d)$ since $d^2\beta_{D-1}/J\le d/J<1$,
and has $\Lambda(\epsilon)\le\Lambda(\delta)$.
Indeed $\epsilon^{d+1/d}=
\delta^{\beta_{D-1}}\Lambda(\delta)^{B_D+N_{D-1}}$,
so the second term is bounded by a multiple of the first.
The first is $C\delta^{\beta_D}\Lambda(\delta)^{N_D}$,
as claimed.
At depth zero use the log-free estimate already
proved. For the remaining range of $\delta$,
the containment $R_i\subset p_i+C_0T_iB$ and volume comparison
reduce matters to the $L^2$ bound for $M_{\rm ell}$. Testing the indicator of a single member gives the lower bound
one. This also finishes Theorem~\ref{main}, since condition (5)
implies (1) immediately.
\end{proof}

\begin{corollary}\label{artnear:dyadic}
The power estimate holds for planar rectangles with angles $2^{-k}$,
$k\ge0$, or slopes $2^{-k}$, with arbitrary side lengths.
More precisely,
\[
 C_\B(1-\delta)-1
 \lesssim \delta^{1/10}\Lambda(\delta)^{2/5},\qquad 0<\delta<1/2 .
\]
Thus every positive exponent strictly below $1/10$ is admissible.
\end{corollary}
\begin{proof}
The depth bound in this case is direct. Split according to the longer
side and rotate through a right angle if needed. For length $L$,
width $w$ and angle $\theta$ take the inscribed ellipse, with matrix
$\frac12\operatorname{Rot}_\theta\operatorname{diag}(L,w)$.
The rectangle is contained in its $\sqrt2$-dilate. The row norms
are comparable to $L$ and $\max(w,\theta L)$ since $0<\theta\le1$.
For slopes take $\theta=\arctan(2^{-k})\asymp 2^{-k}$.
Use the first row norm divided by the second for the ratio.
An octave of its reciprocal meets at most two ratio octaves.
If $w\ge\theta L$, a row ratio in $[2^j,2^{j+1})$ gives
$2^jw\asymp L$. Multiplying the second row by $2^j$ makes both
row norms comparable to $L$ and the determinant comparable to
$L^2$, so both singular values are comparable to $L$. Otherwise the octave fixes $\theta$ up to
boundedly many choices. Rotate each such sublist to the axes, where
one further ratio octave makes it round. This gives depth at most
two. The general bound alone gives every exponent below $1/50$.

As in Theorem~\ref{artnear:main}, it suffices to consider finite
lists of successful rectangles for $f=\ind_E$, $0<|E|<\infty$.
At the \emph{first} ratio restriction the
rectangles with $w<\theta L$ already belong to boundedly many fixed
frames. The strong maximal estimate at the beginning of the proof
of Theorem~\ref{artnear:main} gives excess $O(\delta^{1/2})$ in
each such frame. For $w\ge\theta L$ the same exponent follows
by the one-block argument after the indicated row rescaling.
These estimates hold for every input and every sublist in this
ratio restriction, also after rounding since a rounded octave meets
at most two original ones.

Work on one of the two pieces selected by the longer side. Write
$T=KW$, $K=\operatorname{diag}(L_1,L_2)$, and let $j$ be given by
$2^j=L_1/L_2$ using the rounded lengths. We retain $P,A,\Delta$
from that proof with singleton blocks. We construct nonnegative
measurable functions $V_j$ satisfying
\begin{equation}\label{artnear:shift28}
 \begin{aligned}
 |(P-A)f(x)|&\le V_j(y)\qquad(x,y\in R_i,\ i\text{ of index }j),\\
 \sum_j\|V_j\|_{2,\infty}^2&\lesssim\Lambda(\epsilon)^2\|f\|_2^2.
 \end{aligned}
\end{equation}
Here $\|V\|_{2,\infty}=\sup_{t>0}t|\{|V|>t\}|^{1/2}$.
The point of the construction is to avoid a growing overlap
in the angular projections.

Take an even smooth cutoff $\eta$, equal to one on $[-1,1]$
and zero outside $[-2,2]$. In the variables $\zeta=K\xi$
put a cutoff $\eta(\zeta_2/(b_0\zeta_1))$ about the first
axis, and its counterpart about the other. Fix $b_0>0$ so small
that the supports are disjoint off the origin and
$|W^{\mathsf t}\zeta|\gtrsim|\zeta|$ on both, by the row bounds.
Let $Q_j$ have symbol one minus the two cutoffs. To decompose
the first cutoff write $\varphi(t)=\eta(t)-\eta(2t)$ and use
\[
 \eta\big(\zeta_2/(b_0\zeta_1)\big)
 =\sum_{b=b_0 2^{-\ell},\ \ell\ge0}
            \varphi\big(\zeta_2/(b\zeta_1)\big)
 \quad\text{a.e.}
\]
Let $Q_{j,b}$ project onto $1/2\le|\zeta_2/(b\zeta_1)|\le2$.
These multipliers depend on the rounded lengths only through
$j$. For each fixed $b$, Plancherel gives
\begin{equation}\label{artnear:overlap28}
 \sum_j\big(\|Q_j f\|_2^2+\|Q_{j,b} f\|_2^2\big)\lesssim\|f\|_2^2
\end{equation}
uniformly in $b$, since $|\zeta_2/\zeta_1|=2^{-j}|\xi_2/\xi_1|$.
We use the same construction with coordinates reversed.

\smallskip\noindent\emph{The central multiplier.}
Use the density estimates for $P$ and $A$ in the proof of
\eqref{artnear:local26}, now with $d=2$ and two singleton blocks.
For $3/2\le q<2$ and $y\in R_i$ these give
\[
 |Pg(x)|^q\lesssim\epsilon^{q-2}\Lambda(\epsilon)
                         \avg_{D_i}|g|^q,\qquad
 |Ag(x)|^q\lesssim M_{\rm str}(|g|^q)(y).
\]
The second estimate is uniform since each singleton density
is bounded in $L^{q'}$ with $2<q'\le3$.

Let $M_{{\rm ell},j}$ use only the ellipsoids with this rounded
ratio and their translates and dilates, so that it sees every
required $D_i$. By the same split, the restricted
ellipsoid maximal operator is dominated by a bounded sum of
strong maximal functions. Indeed for $w\ge\theta L$ use the
rescaled coordinates for this octave, enclosing every ellipse by
a square of comparable area. For $w<\theta L$ enclose each ellipse
in its rectangle, using only the boundedly many frames for that
octave. The frames can depend on $j$ since we estimate each
index separately. In each frame write $M_l$ for the interval
maximal operator in variable $l=1,2$. For $1<p\le2$,
Jensen gives $(M_{\rm str}h)^p\le M_2((M_1h)^p)$ a.e.
The weak $(1,1)$ bound in the second variable and the strong
$L^p$ bound in the first yield
\[
 |\{M_{\rm str}h>t\}|\lesssim t^{-p}\|M_1h\|_p^p
       \lesssim t^{-p}(p-1)^{-p}\|h\|_p^p .
\]
The constants are uniform under the coordinate changes, since
the same Jacobian multiplies both sides.
For the centered maximal operators used below on homothetic
rectangles of a fixed shape, a weak $(1,1)$ bound follows by
domination by the uncentered operator for the same shape.
Rescale to squares and use finite sublists of successful open
squares. Retain disjoint squares greedily in decreasing size and
cover all others by their triples. The resulting weak constant
is at most nine, independent of the aspect ratio.

Now put $p=1+1/\Lambda(\epsilon)$, $q=2/p$, taking
$\Lambda(\epsilon)\ge3$ so $q\ge3/2$. For $g=Q_jf$ the preceding
pointwise estimates give $|(P-A)g(x)|\le V_j^0(y)$ where
\[
 V_j^0=C\big[\epsilon^{q-2}\Lambda(\epsilon)
       (M_{{\rm ell},j}(|g|^q)+M_{\rm str}(|g|^q))\big]^{1/q}.
\]
By the distribution estimate and $pq=2$,
\[
 \|V_j^0\|_{2,\infty}^2
 \lesssim\epsilon^{-2(p-1)}\Lambda(\epsilon)^{2p}\|Q_jf\|_2^2
 \lesssim\Lambda(\epsilon)^2\|Q_jf\|_2^2 .
\]

\smallskip\noindent\emph{The pieces near an axis.}
For the first axis let $\psi$ give a smooth dyadic partition
of unity on the punctured line, with generating function supported on $1/2\le |t|\le2$.
For $h\in 2^{\mathbb Z}$ consider
\[
 \Delta(\zeta)\varphi\big(\zeta_2/(b\zeta_1)\big)\psi(\zeta_1/h).
\]
Under $\zeta=(hu,bhv)$ this multiplier has support in a fixed
compact set with $|u|,|v|\asymp1$, and all derivatives in $u,v$
through order six, including order zero, are bounded by $C c_{h,b}$
where
\[
 c_{h,b}=\min(bh,1)(1+h)^{-1}(1+\epsilon h)^{-2}.
\]
Indeed, writing $m$ for the multiplier of $\mu$, we have
\[
 m(\zeta)=\frac1{1-\epsilon}\int_\epsilon^1
  e^{2\pi i s Wa\cdot\zeta}\widehat\rho(-sW^{\mathsf t}\zeta)\,ds,
 \qquad
 \Delta=m(\zeta)-m(\zeta_1,0)m(0,\zeta_2).
\]
On the segment $(hu,tbhv)$, $0\le t\le1$, each derivative of $m$
in $\zeta$ of order $n\le7$ is bounded by
\[
 C_n\int_\epsilon^1 s^n(1+sh)^{-n-4}\,ds
 \lesssim_n (1+h)^{-n-1}(1+\epsilon h)^{-2}.
\]
This follows by rapid decay and the uniform lower bound on
$|W^{\mathsf t}\zeta|$ in the cone. Each normalized derivative of total order
$n$ costs at most $h^n$ in the chain rule. For $bh\ge1$ this
already bounds both terms of $m(hu,bhv)-m(hu,0)$ as required.
For $bh<1$ use
\[
 m(hu,bhv)-m(hu,0)=bhv\int_0^1
                (\partial_2m)(hu,tbhv)\,dt .
\]
Even after six normalized derivatives, each term retains the
factor $bh$ and uses a derivative of $m$ of order at most seven. The remaining term
$m(hu,0)(1-m(0,bhv))$ has the same bounds. For $bh<1$ use
$m(0,0)=1$ and the uniform moment bounds of $\mu$. For $bh\ge1$
use the preceding derivative estimate on the second axis with
$h$ replaced by $bh$. The rescaled cutoffs have bounded derivatives.

Integration by parts gives the following kernel majorant in the
displacement $Kz$, with respect to $dz$,
\[
 C c_{h,b}\,bh^2(1+h|z_1|+bh|z_2|)^{-5}.
\]
Write $M_{j,h,b}$ for the centered maximal operator using
homothetic rectangles of side lengths
$L_1\max(1,h^{-1})$, $L_2\max(1,(bh)^{-1})$. Their aspect ratio
depends only on $j,h,b$. The annular factor is supported where $Q_{j,b}$ equals one.
We can thus replace $f$ by $G=Q_{j,b}f$ before applying the
localized multiplier, keeping its smooth kernel unchanged.
At $x$ this term is bounded for every $y\in R_i$ by
\begin{equation}\label{artnear:boxes28}
 C c_{h,b}[(1+h)(1+bh)]^{1/2}
                 M_{j,h,b}(|G|^2)(y)^{1/2}.
\end{equation}
Indeed, decompose the kernel bound into normalized box averages
on $h|z_1|,bh|z_2|\le 2^\ell$, $\ell\ge0$, with coefficients
$O(c_{h,b}2^{-3\ell})$. Since $|K^{-1}(x-y)|\lesssim1$, each
physical box centered at $x$ fits in a rectangle of the indicated
shape centered at $y$ at scale $C2^\ell$, with a volume increase
of at most $C(1+h)(1+bh)$. Cauchy--Schwarz on the original box
before this enlargement gives \eqref{artnear:boxes28}.

Let $V_{j,b}$ be the sum of \eqref{artnear:boxes28} over $h$.
The centered operators have a uniform weak $(1,1)$ bound by
diagonal rescaling. For arbitrary sums we use the equivalent norm
$\sup_{0<|F|<\infty}|F|^{-1/2}\int_F |V|$, between
$\|V\|_{2,\infty}$ and $2\|V\|_{2,\infty}$ by layer cake. Thus
\[
 \|V_{j,b}\|_{2,\infty}
 \lesssim \|Q_{j,b}f\|_2
  \sum_h c_{h,b}[(1+h)(1+bh)]^{1/2}
 \lesssim \sqrt b\,\Lambda(\epsilon)\|Q_{j,b}f\|_2 .
\]
For $h\le1$ the summands are $O(bh)$, for $1<h<1/b$
they are $O(b\sqrt h)$, and for $h\ge1/b$ they are
$O(\sqrt b(1+\epsilon h)^{-2})$.

Add $V_j^0$, the $V_{j,b}$ and their counterparts at the second
axis to form $V_j$. These bounds give the first assertion of
\eqref{artnear:shift28} pointwise. Indeed, for any frozen
parameters the product $\Delta(K\xi)\widehat f(\xi)$ is integrable
by Cauchy--Schwarz since the physical kernels belong to $L^2$.
The multipliers of the partition have bounded absolute sum,
so the Fourier integrals may be summed at every $x$.
For the second assertion, for either axis use the equivalent
norm and the triangle inequality in $\ell^2(j)$ to get
\[
 \left(\sum_j\left\|\sum_b V_{j,b}\right\|_{2,\infty}^2\right)^{1/2}
 \lesssim \Lambda(\epsilon)\sum_b\sqrt b
             \left(\sum_j\|Q_{j,b}f\|_2^2\right)^{1/2}
 \lesssim \Lambda(\epsilon)\|f\|_2.
\]
The last step uses \eqref{artnear:overlap28} for each fixed $b$
and convergence of $\sum_{\ell\ge0}\sqrt{b_0 2^{-\ell}}$.
Finite sums suffice by monotone convergence of the nonnegative
majorants. Add the central bound using the same overlap estimate.

\smallskip\noindent\emph{Returning to the halo.}
For $\delta\le c\epsilon^2$ the marginal comparison leaves only
points with $|(P-A)f(x)|>3\epsilon$, at a relative cost of
$O(\epsilon^{1/2})$ for all discarded points. Each remaining
witness lies entirely in $H_j=\{V_j>3\epsilon\}$. Apply the first
ratio estimate above to the sublist contained in $H_j$ with
input $E\cap H_j$. Summing in $j$ and using
\eqref{artnear:shift28} bounds the relative excess by
\[
 C\epsilon^{1/2}+C\epsilon^{-2}\Lambda(\epsilon)^2\delta^{1/2}.
\]
Take $\epsilon=\delta^{1/5}\Lambda(\delta)^{4/5}$ for sufficiently
small $\delta$. Then $\delta=o(\epsilon^2)$ and
$\Lambda(\epsilon)\le\Lambda(\delta)$, proving the asserted bound.
For larger $\delta<1/2$ use the depth-two $L^2$ estimate.
\end{proof}

\subsection*{Products with coupled scales}
Let $\mathcal A,\mathcal D$ be nonempty families of bounded
nonempty open sets in $\R^m,\R^n$. Let $\mathcal L$ consist of
products $R\times S$, with $R\in\mathcal A$, $S\in\mathcal D$,
such that both coordinate projections of the family of pairs are
onto. Require all translates of each allowed product, but allow
arbitrary restrictions on the pairs of shapes and scales. All
observers in a member may use it. For $0<\delta<s<1$,
\[
 \begin{split}
 \max\{C_{\mathcal A}(1-\delta),C_{\mathcal D}(1-\delta)\}
 &\le C_{\mathcal L}(1-\delta)\\
 &\le C_{\mathcal A}(1-s) C_{\mathcal D}(1-\delta/s).
 \end{split}
\]
For the upper bound choose a Borel representative of an input $E$
of positive finite measure and take a finite list of successful
products $R_i\times S_i$. With $E_y=\{x:(x,y)\in E\}$ put
\[
 Y_i=\{y:|E_y\cap R_i|>(1-s)|R_i|\},\qquad
 F=\bigcup_i R_i\times Y_i .
\]
These sets are measurable by Fubini and finiteness of the list.
For almost every $y$ the first halo bound on that slice gives
$|F_y|\le C_{\mathcal A}(1-s)|E_y|$. Also
$|S_i\setminus Y_i|<(\delta/s)|S_i|$ by integrating the deficit.
Thus for each $x\in R_i$ the second slice $\{y:(x,y)\in F\}$
activates $S_i$ at $1-\delta/s$. Integrate the second halo
bound and exhaust by finite lists. Zero-measure slices activate
nothing, and an infinite upper bound needs no argument.

For the first lower bound take any finite list $R_i$ successful
on $E_0$ at $1-\delta$ and choose one partner $S_i$ per item.
If $H$ exceeds all partner diameters, then with $Q_L=(-L,L)^n$
and $L>H$ the halo of $E_0\times Q_L$ contains
$(\bigcup_iR_i)\times Q_{L-H}$. Indeed translate the partner
alone to contain the designated observer while staying inside
$Q_L$. Let $L\to\infty$ and exhaust. Interchange the factors
for the other bound.

Hence the limit one is equivalent to that limit in both factors.
Powers $a,b>0$ for their respective excesses give the power
$ab/(a+b)$ by taking $s=\delta^{b/(a+b)}$. 

\smallskip\noindent\emph{Several factors and sharpness.}
Let $\mathcal L$ consist of products of $k$ open bounded sets of
positive volume, with all translates of each allowed tuple. Denote
the projected families by $\mathcal A_j$. Write $\Lambda(u)=1+\log(1/u)$.
Induction, grouping the first $k-1$ coordinates of the tuple
together with just their allowed combinations, gives
\[
 \max_j C_{\mathcal A_j}(1-\delta)\le C_{\mathcal L}(1-\delta)
 \le \prod_{j=1}^k C_{\mathcal A_j}(1-u_j),
 \qquad 0<u_j<1,\quad \prod_j u_j=\delta .
\]
Suppose $C_{\mathcal A_j}(1-u)-1\lesssim u^{a_j}\Lambda(u)^{b_j}$
for small $u$, with $a_j>0$ and $b_j\in\R$. Then as $\delta\downarrow0$,
\[
 C_{\mathcal L}(1-\delta)-1\lesssim\delta^a\Lambda(\delta)^b,
 \qquad
 a=\Big(\sum_j1/a_j\Big)^{-1},\quad b=a\sum_j b_j/a_j .
\]
Indeed the choices
$u_j=\delta^{a/a_j}\Lambda(\delta)^{(b-b_j)/a_j}$
have product $\delta$ and $\Lambda(u_j)\asymp\Lambda(\delta)$,
so the individual excesses have the same upper bound.

A single allowed product $P=\prod_j P_j$ gives the reverse
estimate if each factor admits a linear functional $\ell_j\ne0$
with $\sup_{P_j}\ell_j=0$ after translation and
\[
 \frac{|\{z\in P_j:\ell_j(z)>-t\}|}{|P_j|}
     \lesssim t^{1/a_j}\Lambda(t)^{-b_j/a_j}
                         \qquad(t\downarrow0).
\]
By a further translation in the supporting hyperplanes place
a contact point of each $\overline{P_j}$ at the origin. Then
$0\in\overline P$. Put $\ell(x)=\sum_j\ell_j(x_j)$, take
$H>1+2\diam P$ and set
\[
 E=\bigcup_{|v|<H,\ \ell(v)<0}(P+v).
\]
This bounded open set lies in $\{\ell<0\}$ and belongs to its
own halo at every level below one, point by point. For $|x|<1$
and $0<\ell(x)<h$ choose $z\in P$ with $\ell(z)>-h$.
The observer $x$ can use $P+x-z$. Every $y$ in this witness
with $\ell(y)<0$ belongs to $E$. Indeed choose $w\in P$ with
$\ell(w)>\ell(y)$ and use $v=y-w$, for which
$|v|\le |x|+\diam P+|w|<1+2\diam P$. The missed fraction is therefore bounded by
the relative volume of $\{u\in P:\ell(u)>-2h\}$.
Each $\ell_j(u_j)$ is negative, so this set lies in the product
of the indicated caps. Its relative volume is
$O(h^{1/a}\Lambda(h)^{-b/a})$. Taking
$h=c\delta^a\Lambda(\delta)^b$ gives a strict deficit below
$\delta$ for a sufficiently small fixed $c>0$ and all sufficiently
small $\delta$, since $\Lambda(h)/\Lambda(\delta)\to a$.
The slab in the unit ball has volume comparable to $h$ by slicing.
This proves the lower bound without any requirement of simultaneous
shrinking of the factors.

For instance suppose each projection consists of translates and
positive dilates of a fixed bounded open convex body with $C^{1,1}$
boundary in dimension $d_j$. Put $d=\sum_j d_j$. Then
\[
 C_{\mathcal L}(1-\delta)-1\asymp\delta^{2/(d+k)} .
\]
The upper bound uses Theorem~\ref{au:ball} below with
$a_j=2/(d_j+1)$, $b_j=0$. For the lower bound take an enclosing
ball touching the closure of each chosen factor at a farthest
point from a fixed center. The supporting plane of the ball
there gives a cap of height $t$ contained in a cylinder of
height $t$ and transverse radius $O(\sqrt t)$, as required.
For axis-parallel rectangles the corresponding exponent is
$1/d$ even with coupled scales. Use the strong maximal estimate
in the proof of Theorem~\ref{artnear:main} and take the sum of
the coordinates at an upper corner. Its cap is contained in a
simplex of volume $t^{d_j}/d_j!$ in each factor.

\subsection{The role of homothecy invariance}
The formulation of \cite[Problem~7]{Overview} without invariance
has a negative answer. Compare the example preceding Problem~4
there. In dimension $d\ge2$ take all balls and all ellipsoids of
diameter greater than one. This is a density basis by its small
members. A finite global test at any $0<\alpha<1$ would give the
same test for all ellipsoids. Indeed, dilate any finite list of
witnesses and its input by a common factor making every diameter
greater than one, then exhaust the original halo.

For a contradiction use Lemma~\ref{artgeo:rank} on the ellipsoids
obtained from the unit ball by the maps
$(u,v,w)\mapsto(u,au+\epsilon v,w)$, $w\in\R^{d-2}$.
With the first two rows active and $L_{i,S}=1$ for the first row,
the slope is $a$ and residual $\epsilon$. For any height $m$ take
all slopes $\sum_{j=1}^m\pm\beta^j$ with $0<\beta<\tau/10$
and $0<\epsilon<\tau\beta^m/10$. At step $j$ use the two partial
sums including the new sign as centers. Their distance is
$2\beta^j$, and the tail plus the residual is at most
$\beta^{j+1}/(1-\beta)+\epsilon<2\tau\beta^j$.
This gives arbitrary rank. Hence every global constant is infinite.

\section{A consequence for directional averages}\label{sec:dir}
For $1\le k<d$ let $\Sigma$ be a nonempty collection of
$k$-planes through the origin. Write $B_V(R)$ for the radius-$R$
ball in $V$ centered at zero. On $C_c(\R^d)$ let $D_\Sigma f(x)$
be the supremum of the averages of $|f|$ on $x+B_V(R)$ with
$V\in\Sigma$, $R>0$, using $k$-dimensional volume. Let $\mathcal P$
consist of all translates of
$B_V(R)+B_{V^\perp}(w)$ for $0<w\le R$. Compare
\cite{DP,PTZ} for subspace and directional operators.
Initially boundedness of $D_\Sigma$ means an $L^p$ inequality on
$C_c$. The supremum there is lower semicontinuous, being a supremum
of continuous functions. Give the Grassmannian the metric
$\|P_V-P_W\|$ for the orthogonal projections, and write
$N_r(F)$ for the least number of radius-$r$ balls covering $F$.

\begin{corollary}\label{dir}
Boundedness of $D_\Sigma$ on one $L^p$, $1<p<\infty$, is equivalent
to a finite one-level test for $\mathcal P$ and to uniform depth
for its ellipsoids of semiaxes $R,w$ on $V,V^\perp$, respectively. Under these conditions both operators
are bounded for every $1<p<\infty$, and the closure of $\Sigma$
in the Grassmannian is countable. Moreover, for some integer $a\ge0$
its $(a+1)$st derived set is empty, and for every $0<r\le H$,
\begin{equation*}\tag{D}\label{dir:cover26}
 N_r(\overline\Sigma\cap B(V,H))\lesssim (1+\log(H/r))^a
 \qquad\text{uniformly in }V .
\end{equation*}
\end{corollary}
\begin{proof}
For continuous compactly supported inputs,
\[
 D_\Sigma f\le M_{\mathcal P}f\lesssim_d D_\Sigma(M_{\rm ball} f),
\]
where the ambient ball maximal operator is uncentered.
For the first bound send $w$ to zero in centered plates.
For the second, a plate containing $x$ fits in the plate centered
at $x$ with both radii doubled. Average ambient ball averages
of radius $4w$ over centers $x+u$, $u\in B_V(4R)$.
Each point $x+v+z$ of the doubled plate, with $v\in V$,
$z\in V^\perp$, is counted for all $u\in v+B_V(w)$.
The resulting density there is at least $c_d/(R^kw^{d-k})$.

The density computation uses only the fixed-radius ball
average inside $D_\Sigma$, so the right inequality is a
pointwise assertion for the displayed continuous majorant before
invoking any extension of $D_\Sigma$.
The function $M_{\rm ball} f$ inherits the uniform modulus of
continuity of $f$ by translating the balls. Apply the hypothesized
$D_\Sigma$ bound to increasing continuous compact cutoffs times this
function and use monotone convergence. The plate bound extends to
$L^p$ by approximating in norm and passing to each fixed plate
average by H\"older, then applying Fatou to the supremum. Conversely
the first inequality gives the $D_\Sigma$ bound and extension by
density. For each centered pair of plate and ellipsoid we have
$E\subset P\subset\sqrt2 E$. Thus the plate test gives depth
for the outer ellipsoids, hence also for $E$ by rescaling.
In the reverse direction use the maximal operator of all
translates and dilates of the ellipsoids to bound the plate
operator by volume comparison. Theorems~\ref{main}, \ref{artgeo:depth}
and~\ref{art:analytic} now give the equivalences and the full range.

To prove the assertion about directions, represent a plane by
a matrix with $k$ orthonormal columns. Select $k$ rows on which
the absolute determinant is maximal and permute them to the top.
The top square matrix $U_0$ is invertible. Multiplication on the
right by $U_0^{-1}$ gives a frame with upper block $I$ and
lower block $A$. Thus the plane is the graph
$(x,Ax)$. Each entry of $A$ has modulus at most one by Cramer's
rule, since its numerator replaces one row of $U_0$ by a remaining
row. These finitely many charts have uniform matrix bounds. In a fixed chart the images of the unit ball
under $(x,y)\mapsto(x,Ax+\epsilon y)$, $0<\epsilon<1$, lie inside
plates of radii $C_d,\epsilon$ with comparable volumes, by
orthogonal projection. The maximal operator of all their translates
and dilates thus has the $L^2$ bound from the plates and hence a
finite test. For each row $a$ of $A$, the first $k$ rows and this
output row are active in Lemma~\ref{artgeo:rank}, with base length
one, slope $a$ and residual $\epsilon$. Indeed the base rows
are the first $k$ coordinate vectors, and subtraction of $a$
leaves just one nonzero entry $\epsilon$ in the extra row.
Consequently $\tau$ and the rank bound $R_*$ are independent
of $\epsilon$, the row and the finite sublist.

We can take $a=R_*$ for the entire set of planes, with $R_*$
a common integer bound for all the charts. First, the same row
bound holds for every projection $\omega^{\mathsf t} A$,
$|\omega|=1$ in $\R^{d-k}$. Rotate the last $d-k$ output coordinates
so their first row is the combination with coefficients $\omega$.
The base rows are unchanged, the extra residual has Euclidean norm
$\epsilon$ and maximum norm at most $\epsilon$, and the test
constant is unchanged.

On a chart use the operator norm for matrices. Consider the same
binary trees as in \eqref{artgeo:fork}, except that centers are
matrices, the residual is zero and the relative tolerance is
$\gamma>0$. Thus every matrix below child $l$ must lie within
$\gamma\|A_0-A_1\|$ of that child's center $A_l$.
For a sufficiently small fixed $\gamma$ such trees have height
at most $R_*$. Indeed a tree of height $R_*+1$ uses
$N=2^{R_*+1}-1$ nonzero differences $D=A_0-A_1$. For each
choose a unit vector $v_D$ with $|Dv_D|=\|D\|$. There is one
unit $\omega$ with
\[
 |\omega^{\mathsf t}D|\ge|\omega^{\mathsf t}Dv_D|
      \ge b\|D\| \quad\text{for all }D,
\]
where $b>0$ depends only on $d,N$. For $d-k=1$ this is immediate.
Otherwise, for each unit vector $u$ the fraction of directions
with $|\omega\cdot u|<b$ is $O_d(b)$ for $b<1/2$, by spherical
slicing. Choose $b$ so the sum of the $N$ fractions is below one.
Take $\gamma=\tau b/4$ and choose the common $\epsilon>0$ smaller
than $\min(1,\gamma\min_D\|D\|)$. Projecting every center and
leaf by this same $\omega$ now gives \eqref{artgeo:fork} at each
vertex, contrary to the row bound.

For the closure $F$ of the matrices in the chart let $F^{(0)}=F$
and $F^{(j+1)}$ be the accumulation points of $F^{(j)}$.
If $F^{(h)}$ is nonempty, in any neighborhood of one of its points
choose two distinct points of $F^{(h-1)}$ and take disjoint child
balls there of radii below $\gamma/2$ times their separation.
Repeat inside the balls, then choose an actual matrix in each
leaf ball. This builds a tree of height $h$, so $F^{(R_*+1)}$
is empty. Each difference $F^{(j)}\setminus F^{(j+1)}$ is
countable by isolation in a countable base. The graph map is
bi-Lipschitz on these bounded matrix sets, by the formulas
\[
 P_V=U(U^{\mathsf t}U)^{-1}U^{\mathsf t},\quad
 U=\begin{pmatrix}I\\A\end{pmatrix},\qquad
 A=(P_V)_{21}(P_V)_{11}^{-1}.
\]
Indeed all matrix factors and the indicated inverses are uniformly
bounded, and $B^{-1}-C^{-1}=B^{-1}(C-B)C^{-1}$. The compact
chart closures cover $\overline\Sigma$, and taking accumulation
points commutes with finite unions. This proves both the derived
set assertion and countability.

For a quantitative bound let a nonempty finite $r$-separated list of
actual matrices in a ball of radius $H$ have tree rank $h$.
Fix $0<\delta$ so $\delta(1+1/\gamma)<1/2$. When $H>r/4$,
partition the list by a grid into at most $P=P(d,\delta)$ classes
of diameter at most $\delta H$. Choose one center in each class
of rank $h$. Any two such centers have distance at most
$\delta H/\gamma$, since otherwise joining the two trees would
increase the rank. Thus the union of all rank-$h$ classes fits
in a single ball of radius $H/2$. Each remaining class lies in a
ball of radius $H/2$ and has rank at most $h-1$.
Rank zero and $H\le r/4$ each permit at most one matrix.
With $J=\max(0,\lceil\log_2(4H/r)\rceil)$ the cardinality is
therefore at most $\sum_{i=0}^{h}P^i\binom Ji$, by Pascal's identity.
In each chart the actual planes in $B(V,2H)$ correspond to
matrices in a ball of radius $C_dH$. Take a maximal
$c_dr$-separated subset there with $c_d$ small. These finite
nets cover the actual planes by balls of radius $r/2$, hence
their closures by balls of radius $r$. Summing over the finite
charts gives \eqref{dir:cover26} with $a=R_*$.

Finally, countability identifies the extension with actual plane
averages almost everywhere on $L^p$. By Fubini, on almost every
slice for each plane the input is locally integrable, and rational
radii suffice by continuity of the integrals. Each fixed average
contracts $L^p$ by Minkowski. From continuous compact approximants
choose a subsequence giving almost everywhere convergence of all
these countably many averages. Fatou yields the same bound on
the pointwise supremum, which agrees with the extension by
sublinearity and density.
\end{proof}

For $k=1$ identify a unit direction with its unoriented line.
The symmetric operator is precisely the one in \cite{PR}.
The same boundedness criterion holds for one-sided averages,
even if only one orientation of each line is available. Indeed,
let $D^+$ take the supremum over the chosen forward intervals
starting at the observer and let $\check f(x)=f(-x)$. Then
\[
 D^+f(x)\le2D_\Sigma f(x),\qquad
 D_\Sigma f(x)\le\tfrac12\big(D^+f(x)+D^+\check f(-x)\big).
\]
The first inequality follows by including the reflected interval,
and the second by splitting at $x$. Reflection preserves $L^p$
norms. Arbitrary intervals containing $x$ give the same criterion
by splitting them into the two one-sided intervals.
This gives a geometric criterion for the operator discussed
in \cite[Section~2]{hag} and independence of the classes
$\mathrm{Max}_p(d)$ from $1<p<\infty$ as asked after
Theorem~C of \cite{PR}. Peng, Tang and Zheng \cite{PTZ} also
obtain the all-exponents implication for lines and tubes by
a projective tree criterion. We make no identification with
a specified notion of lacunarity.

\section{The coefficient in the indicator bound}\label{sec:strict}
Here $\B$ may consist of arbitrary bounded nonempty open sets.
Each point of a member may use it. Assume invariance under translations
and positive dilations, and differentiation of indicators.
The replication argument in Section~\ref{art:lp} used no convexity,
so every $C_\B(\alpha)$ is finite.

\begin{theorem}[Linear excess at one]\label{art:unit}
For $d\ge2$ and small $\delta>0$,
$C_\B(1-\delta)-1\gtrsim_\B\delta^{2/(d+1)}$.
On the line either $\sup_{R\in\B}\diam R/|R|<\infty$ or
\[
 C_\B(1-\delta)-1\gtrsim\delta\log(1/\delta)
                   \qquad(0<\delta\ll1).
\]
Thus a linear upper bound on the excess forces dimension one and
weak type $(1,1)$.
\end{theorem}
\begin{proof}
For $d\ge2$ enclose a fixed member in a closed ball touching
its closure. Choose coordinates with the ball below and tangent to
$x_d=0$ at zero. The region above $-2h$ inside this ball has volume
$O(h^{(d+1)/2})$, since the cross-sections have radius $O(\sqrt h)$.
Take a large fixed open box $E$ below this hyperplane with top face
centered at zero. Cover each point of $(-1,1)^{d-1}\times(0,h)$ by
translating a point of the member within $h$ of contact to that
observer. The vertical translation is at most $2h$. Only the indicated
cap can escape the box, chosen large enough for all $0<h<1$.
Take $h=c\delta^{2/(d+1)}$ with $c$ small for strict success.
The interior of $E$ is covered by small copies, giving the lower bound.

On the line adapt the two-point sampling of
\cite[Proposition~12.2]{Boundary}. If the ratio is unbounded, normalize
a sequence $G\subset(0,1)$ to diameter one and write $g=|G|\to0$,
$d\mu_G=\ind_G\,dx/g$. For every fixed $L>0$,
\begin{equation}\label{art:diffuse}
 \sup_{|I|=Lg}\mu_G(I)\longrightarrow0 .
\end{equation}
Indeed if an interval $I$ centered at $z$ captures mass $\beta>0$
along a subsequence, choose $y\in G$ with $|y-z|>1/3$.
Dilations about $z$ by factors in $[1,2]$ sweep $y$ over an
interval of length at least $1/3$ while the concentric double of $I$
captures at least $\beta$ of each copy. This contradicts finiteness
at level $\beta/2$, since $2Lg\to0$.

Fix $M>1$ and take $N=\lfloor M/g\rfloor$ independent copies
$R_i=a_i+s_iG$, with $a_i,s_i$ independently uniform on
$[-4,4]$ and $[1,2]$. Fix $(a_1,s_1)$ with $a_1\in[-1,1]$ and take expectations
only over the other maps.
Let $Z$ be the relative length of $R_1$ missed by all other copies.
Each point of $R_1\subset[-1,3]$ is covered by one other copy with
probability $p=\tfrac18\int_1^2sg\,ds=3g/16$, since the entire
translation range for coverage lies in $[-4,4]$. Thus conditionally
$\mathbb E Z=(1-p)^{N-1}\to e^{-3M/16}$. For two such points at
distance $u>0$ the probability of joint coverage by one copy is
\[
 q(u)=\tfrac18\int_1^2 s|G\cap(G+u/s)|\,ds
                    \lesssim\min(g,g^2/u).
\]
For the second bound substitute $v=u/s$ and use
$\int_\R|G\cap(G+v)|\,dv=g^2$. For points $a_1+s_1y,a_1+s_1z$
with $|y-z|\ge Lg$, the joint miss probability
$(1-2p+q(u))^{N-1}$ differs from $(1-p)^{2(N-1)}$ by at most
$(N-1)(q(u)+p^2)\lesssim M/L+Mg$.
The complementary pairs have $\mu_G\times\mu_G$ mass tending
to zero by \eqref{art:diffuse} at length $2Lg$, and the
absolute covariance there is at most one. Indeed $Z$ is the
$\mu_G$ integral of the indicator of noncoverage at $a_1+s_1y$,
so its conditional variance is the double integral of these
covariances.
Integrating the covariance, then sending $L$ to infinity, gives
$\operatorname{Var}Z\to0$ uniformly in the conditioned map.

By Chebyshev and $\Pr(|a_i|\le1)=1/4$, for small $g$ the expected
number of copies with private fraction at least $e^{-3M/16}/2$
is at least $N/8$. Indeed the conditional estimate holds with
any specified index in place of the first, with conditional
probability at least $1/2$ for all sufficiently small $g$.
Summing the individual probabilities uses only linearity of
expectation. The private part consists of points of the
copy in no other copy. Keep these copies in a realization attaining
this count. Their union $U\subset[-4,6]$ has measure at most $10$,
and their lengths sum to at least $Ng/8\ge M/16$.
Choose $M=\log(1/\delta)$ first and then $g$ sufficiently small.
Each private fraction exceeds $\delta/2$. Remove from each such
part a subset of length $\delta|R_i|/2$. For the remaining input $E$
every retained witness still has average $1-\delta/2$. Therefore
\[
 C_\B(1-\delta)-1\ge \frac{|U|-|E|}{|U|}
                  \ge \delta M/320 .
\]
In the bounded-ratio case the interval hulls give weak type $(1,1)$
by Section~\ref{art:lp}.
\end{proof}

\begin{corollary}\label{art:exact}
In the normalization of \cite[Problem~5]{Overview}, assume
$C_\B(1/t)\le\phi(t)$ for all $t>1$, where $\phi$ is finite,
convex, increasing and equal to $t$ on $[0,1]$. Then
\[
 |\{M_\B f>\lambda\}|\lesssim \int_{\R^d}\phi(|f|/\lambda)
                   \qquad(\lambda>0).
\]
\end{corollary}
\begin{proof}
For $0<\delta<1/2$ the chord from one to two bounds the excess by
$(\phi(2)-1)\delta/(1-\delta)$. Theorem~\ref{art:unit} therefore
forces $d=1$ and weak type $(1,1)$. Convexity and the slope one
on $[0,1]$ give $\phi(t)\ge t$, proving the conclusion.
A multiplicative factor greater than one in the hypothesis
would leave a constant term in this estimate.
\end{proof}

\section{Quantitative halo estimates}
\subsection{Interior regularity of the halo}\label{sec:inc}
\begin{proposition}\label{art:inc}
For any nonempty uncentered family of bounded open sets of
positive measure with finite halo, $1<t<s$ implies
\[
 \frac{\Phi(t)}t\le\frac{\Phi(s)}s,\qquad
 0\le\frac1{\Phi(t)}-\frac1{\Phi(s)}
 \le\frac{s-t}{t(s-1)}\left(1-\frac1{\Phi(s)}\right).
\]
Both $\Phi$ and $C_\B$ are locally bi-Lipschitz on their open
parameter intervals.
\end{proposition}
\begin{proof}
The infimum of $|E|/|U|$ over finite nonempty lists of successful
witnesses with union $U$, using inputs $E\subset U$ at level $1/s$,
is $1/\Phi(s)$ by exhaustion of open halos and restriction to $U$.
In both operations below an atom is the set of points having
one prescribed membership pattern in the finite list. Any
specified fraction of a measurable part of an atom can be taken by
cutting it with a coordinate half-space, since the cut measure is
continuous in the position of the bounding hyperplane.
Starting instead at level $1/t$, keep the fraction $t/s$ of the
input on every membership atom of the witnesses, using nonatomicity.
Every average is multiplied by $t/s$. Conversely, to go from $1/s$
to $1/t$, add the fraction $\theta=(s-t)/(t(s-1))$ of the complement
in each atom. An average $a$ becomes $\theta+(1-\theta)a$,
which exceeds $1/t$ if $a>1/s$. Taking infima gives both bounds.
A single witness with an input fraction tending to $1/t$
from above gives $\Phi(t)\ge t$, so the first bound gives
$\Phi(s)-\Phi(t)\ge s-t$. Multiply the second by
$\Phi(t)\Phi(s)$ on compact subintervals to get the upper bound.
\end{proof}

This gives the improvement in continuity asked in
\cite[Problem~11]{Overview} for balls, cubes and strong rectangles
(compare \cite{BeznosovaHagelstein2014,SolCont}). Almost everywhere,
\[
 \frac{C_\B(\alpha)}\alpha\le -C_\B'(\alpha)
 \le \frac{C_\B(\alpha)(C_\B(\alpha)-1)}{1-\alpha},
\]
since the two inequalities, divided by $s-t$ as
$s\downarrow t$, give
$\Phi(t)/t\le\Phi'(t)\le\Phi(t)(\Phi(t)-1)/(t(t-1))$
at each point of differentiability. Use $t=1/\alpha$ and the
almost-everywhere differentiability of locally Lipschitz
functions on an interval. For completeness, on a compact
subinterval let $b_j$ be the step function of slopes of the
linear interpolant of such a function on its $j$th dyadic grid.
These functions are uniformly bounded, and the average of $b_k$
on any $j$-cell equals $b_j$ there for $k\ge j$. Consequently
$\|b_k-b_j\|_2^2=\|b_k\|_2^2-\|b_j\|_2^2\to0$ as $j,k\to\infty$
with $k\ge j$. The integral of the $L^2$ limit gives the original
increments first at grid points, then everywhere by continuity.
The interval differentiation argument in Section~\ref{art:lp}
now gives the asserted derivative almost everywhere.
In one dimension the three operators have $C(\alpha)=2/\alpha-1$
by the one-sided bounds of Section~\ref{art:lp} and the test on
an interval. Indeed $E=(0,1)$ has halo $(1-1/\alpha,1/\alpha)$,
since outside $[0,1]$ the supremal average is the reciprocal of
one plus the distance to $[0,1]$, by extending an interval up
to the far endpoint. Everywhere differentiability and smoothness in higher
dimensions do not follow from these bounds.

\subsection{A covering criterion for the limit at one}

The question at the start of \cite[Section 4]{SolHP} asks which
families have the limit at one. The following test uses only finite
unions and subfamilies. Let $\mu$ be a locally finite Borel measure
on $\R^d$ and $\B$ any nonempty family of bounded open sets with
$0<\mu(R)<\infty$ for all $R\in\B$. Put
\[
 C(\alpha)=\sup_{0<\mu(E)<\infty}
 \frac{\mu\left(\bigcup\{R\in\B:\mu(R\cap E)>\alpha\mu(R)\}\right)}
      {\mu(E)},\qquad 0<\alpha<1 .
\]
Lebesgue measure gives precisely the question in \cite{SolHP}.
Neither invariance nor a differentiation hypothesis is needed.
For $0<h<1$ put
\[
 A(h)=\sup_{\mathcal F}\ \min_{\mathcal S\subset\mathcal F}
 \left\{\frac{\sum_{R\in\mathcal S}\mu(R)}{\mu(U)}:
       \mu\left(U\setminus\bigcup_{R\in\mathcal S}R\right)
                 \le h\mu(U)\right\},
 \qquad U=\bigcup_{R\in\mathcal F}R,
\]
where $\mathcal F$ ranges over nonempty finite subfamilies.
The cost counts overlaps with their full multiplicity.

\begin{theorem}\label{rev:cover}
We have $C(1-\delta)\to1$ as $\delta\downarrow0$ if and only if
$A(h)<\infty$ for every $h>0$ in the stated range. For $0<\beta<1$,
\[
 C(1-\delta)-1\lesssim\delta^\beta
   \quad\Longleftrightarrow\quad
 A(h)\lesssim h^{-(1-\beta)/\beta}
\]
as the respective parameters decrease to zero. The equivalence
also holds with two-sided comparisons.
\end{theorem}
\begin{proof}
For any finite collection of successful witnesses at $1-\delta$
the missed part of its union costs at most $h\mu(U)$. The part
outside the input on selected witnesses costs at most
$\delta A(h)\mu(U)$. Indeed, choose a minimizing sublist for
this very union and sum the missing measures with multiplicity.
Every open halo has a countable subcover, so increasing finite
unions exhaust its measure, even for atomic $\mu$. This and
the test on one member give
\[
 0\le 1-1/C(1-\delta)\le h+\delta A(h),
 \qquad 1/\infty=0.
\]
This gives sufficiency by first fixing $h$ and then sending $h$
to zero, or quantitatively by taking $h=\delta^\beta$.

Conversely let $V$ be the union selected so far, initially empty,
and write $e=\mu(U\setminus V)/\mu(U)$. Whenever
$C(1-t)(1-e)<1$ with $C(1-t)<\infty$ there is a member $R$ with
$\mu(R\setminus V)\ge t\mu(R)$. Otherwise the entire union would
lie in the $1-t$ halo of $V$, a contradiction. For $\mu(V)=0$
the assertion is immediate. If the limit is one, fix $t>0$ small
with $C(1-t)(1-h)<1$. Add such a member while $e>h$. Each step
uses a new member, and summing the gains gives $A(h)\le1/t$.

For a power bound take instead $t=c e^{1/\beta}$, where $c>0$ is
small enough that $C(1-t)\le1+e/2$ for all $0<e\le1$. A step
from $e$ to $e'$ costs at most $c^{-1}(e-e')e^{-1/\beta}$
in normalized volume. All steps except the last cost together
at most $c^{-1}\int_h^1 u^{-1/\beta}\,du$. The last costs at
most $c^{-1}h^{1-1/\beta}$. This proves the claimed estimate.

If also $C(1-\delta)-1\gtrsim\delta^\beta$, the first display
of the proof bounds $1-1/C(1-\delta)$, which is at least $c_0\delta^\beta$
for small $\delta$. Taking $h=c_0\delta^\beta/2$ gives the
matching lower bound for $A$. Conversely suppose
$A(h)\ge a h^{1-1/\beta}$ for small $h$ and the upper bounds
hold. Run the variable-step procedure to residual at most $Lh$,
where $L>1$ is fixed large enough that the cost is at most
$(a/2)h^{1-1/\beta}$. This is possible because $1-1/\beta<0$.
Take $h$ small enough that $Lh<1$ and the $t$ below is in
$(0,1)$ with finite constant. If $C(1-t)(1-h)<1$, finish with the fixed
step $t$, costing at most $Lh/t$. Choosing
$t=(4L/a)h^{1/\beta}$ gives a combined cost at most
$(3a/4)h^{1-1/\beta}$ for every list, contradicting the
lower bound for $A(h)$ even if the supremum is not attained.
Hence $C(1-t)-1\ge h/(1-h)$ for these $t$, proving the converse.
\end{proof}

\subsection*{The linear endpoint and the role of atoms}
With $1/\infty=0$ put $D_0(t)=1-1/C(1-t)$ for $0<t<1$ and extend $A$ to zero by requiring
coverage modulo null sets. A finite list is irredundant when
each member has a private part of positive measure, the part
outside all other members.
\par\smallskip\noindent\textbf{Slope formula.}
For every measure in Theorem~\ref{rev:cover},
\[
 \lim_{h\downarrow0}A(h)=A(0)=
 \sup_{\mathcal F\ {\rm irredundant}}
 \frac{\sum_{R\in\mathcal F}\mu(R)}{\mu(\bigcup\mathcal F)}.
\]
If $\mu$ is nonatomic, then in $[1,\infty]$
\[
 \lim_{t\downarrow0}\frac{C(1-t)-1}{t}
 =\lim_{t\downarrow0}\frac{D_0(t)}{t}=A(0).
\]

\begin{proof}
Delete members with null private part until none remain.
This preserves the union modulo null sets. Conversely each fixed
irredundant list forces every member as soon as $h$ is smaller
than the least private measure divided by $\mu(U)$. This proves the first
formula. Exact selection gives $D_0(t)\le tA(0)$. Fix an
irredundant list and $0<\varepsilon<1$. For all sufficiently small
$t$, remove from each private part a subset of measure
$(1-\varepsilon)t\mu(R)$. For clarity, a finite nonatomic
Borel measure on any bounded private part permits every prescribed
submass. Indeed the largest mass of a dyadic subcube tends to zero
under uniform refinement, since otherwise shrinking cubes with
centers tending to a point would give an atom by continuity from
above on concentric balls there. Fill the target from below using
these finite partitions on the unchosen part, leaving a deficit
at most the largest cell mass at each stage. The increasing union
has the required mass. The rest of the union is an input on
which every test succeeds strictly. Thus $D_0(t)/t$ is at least
$1-\varepsilon$ times the ratio of this list. Take the lower
limit before the supremum over lists. If $A(0)$ is finite then
$D_0(t)\to0$ and $C(1-t)-1=D_0(t)/(1-D_0(t))$. Otherwise
$C(1-t)-1\ge D_0(t)$ suffices.
\end{proof}

The nonatomic assumption in the slope formula is essential.
For a single unit atom and a family consisting of one open
neighborhood of it, $A(0)=1$ but $C(1-t)=1$ for all $0<t<1$.

\subsection{The sharp exponent for balls}

The sharp near-one estimate for Euclidean balls in
\cite[Problem 8]{Overview} is due to Mukherjee \cite{Muk}.
We give a proof by finite selection which also applies to
smooth convex bodies. Here a successful ball contributes the
entire ball to the halo. In the centered weak-type question
of \cite[Problem~1]{Overview} the same test contributes only
its center. The printed Problem~8 also requires care about
the range of $\alpha$.

\begin{theorem}\label{au:ball}
For the uncentered Euclidean ball basis, and more generally for
all translates and positive dilates of a fixed open bounded convex
body with $C^{1,1}$ boundary, put $v=1/\alpha-1$. Then
\[
 C_\B(\alpha)-1\asymp v^{2/(d+1)}+v
                          \qquad(0<\alpha<1).
\]
The constants may depend on the body and the dimension.
\end{theorem}
\begin{proof}
The one-dimensional assertion follows from the one-sided rising sun
bounds and $C_\B(\alpha)\ge1/\alpha$. Let $d\ge2$ and normalize
the body $V$ so $B_d\subset V\subset K B_d$, $K\ge1$.
Given a finite list $V_i=p_i+r_iV$ with union $U$ and $0<h<1$,
we select indices $I$ such that
\[
 \sum_{i\in I}|V_i|\lesssim h^{-(d-1)/2}|U|,\qquad
 \left|U\setminus\bigcup_{i\in I}V_i\right|\lesssim h|U|.
\]

\smallskip\noindent\emph{Grouping by centers and scales.}
Remove duplicates and any member contained in another. At each
dyadic scale $R\le r_i<2R$ choose a maximal $R/8$-separated set
of centers and assign each member to a chosen center at distance at
most $R/8$. For balls, the balls of radius $R/32$ about the chosen
centers are disjoint on each parity of the dyadic scales. Indeed at
scales $R'\le R/4$ the center distance is at least the difference
of the radii by noncontainment. In general separate the scales by
generation modulo $m=\lceil\log_2(4K)\rceil$. For
$R'\le R/(4K)$ the smaller member lies in a ball of radius at most
$R/2$, while the larger contains the ball of radius $R$ about its
center. Thus again the center distance is at least $R/2$.
For centers at the same scale, disjointness follows from
the $R/8$ separation. All the radius-$R/32$ balls lie in $U$, so the sum of $R^d$ over
the groups is $O_{d,K}(|U|)$.

\smallskip\noindent\emph{Radial graphs within a group.}
Translate its chosen center to zero and divide by $R$. Every
normalized member contains $(7/8)B_d$ and lies in $(2K+1)B_d$.
Write a normalized member as $a_i+s_iV$ with $|a_i|\le1/8$
and $1\le s_i<2$. For $V=B_d$ its radial function is
\[
 \rho_i(\omega)=a_i\cdot\omega+
 \sqrt{s_i^2-|a_i|^2+(a_i\cdot\omega)^2}.
\]
Use the $2d$ charts obtained by normalizing $(y,\pm1)$ and
permuting the last coordinate into each position, with
$y\in[-1,1]^{d-1}$. In each chart the functions
$F_i(y)=\rho_i(\omega(y))$ have uniform $C^{1,1}$ bounds.
For balls this follows from the formula. For the general body,
at $z=\rho_i(\omega)\omega$ the outward unit normal $n_i(z)$
satisfies
\[
 n_i(z)\cdot\omega\ge (7/8)/(2K+1)
\]
by the inner ball and the supporting plane. In a boundary chart
of $V$ with a $C^{1,1}$ defining function $F$ and nonvanishing
gradient, solve $F((t\omega(y)-a_i)/s_i)=0$ for $t$.
The displayed transversality bounds the absolute $t$-derivative
below uniformly on finitely many shrunken charts covering the
boundary. Writing $H(t,y)=F((t\omega(y)-a_i)/s_i)$ gives
$\nabla t=-\nabla_yH/\partial_t H$ on the graph. Thus the
gradient is bounded, and $y\mapsto(t(y),y)$ is locally Lipschitz
with a uniform bound. Composing the Lipschitz derivatives of $H$
with this graph and using the same positive lower bound on the
denominator bounds the Lipschitz constant of $\nabla t$.
The bounds are uniform by compactness of the normalized centers,
scales and directions. Subdividing line segments in the parameter
cube gives the same Lipschitz bound on the entire chart.

\smallskip\noindent\emph{Approximating the upper envelope.}
Add the same quadratic to each graph, so
$g_i(y)=F_i(y)+A|y|^2$ are convex with uniformly bounded gradients.
This holds for $2A$ at least the common gradient Lipschitz bound.
For every active pair $(y,i)$, meaning $g_i(y)=\max_j g_j(y)$,
form $y+\nabla g_i(y)$. Partition their bounded range into cubes of
side $\sqrt h$ and retain one active pair per occupied cube.
For two active pairs $(y,i),(z,j)$ in the same cube, the two
supporting plane inequalities give
\[
 \begin{aligned}
 0\le g_i(y)-g_j(y)
 &\le [g_i(y)-g_j(y)]+[g_j(z)-g_i(z)]\\
 &\le (y-z)\cdot(\nabla g_i(y)-\nabla g_j(z))\\
 &\le \tfrac14|(y+\nabla g_i(y))-(z+\nabla g_j(z))|^2
 \le (d-1)h/4 .
 \end{aligned}
\]
Taking $(z,j)$ to be the retained pair and subtracting the common
quadratic proves that the retained maximum of the original radial
graphs loses at most $O_d(h)$ in every direction. Take the union
of the retained indices over the charts. There are
$O(h^{-(d-1)/2})$ such indices. Since the members contain the
origin, their union has radial function $u$ equal to the maximum.
For the retained union with radial function $v$, the missed volume is
$d^{-1}\int_{S^{d-1}}(u^d-v^d)\,dS\lesssim h$ by the uniform
bound on the radii. Restoring $R^d$ and summing
over groups proves the selection estimates.

For a finite list of successful open witnesses at
$\alpha=1-\delta$, assume $|V_i\setminus E|<\delta|V_i|$. With
$h=\delta^{2/(d+1)}$ the estimates give
\[
 |U\setminus E|\lesssim(h+\delta h^{-(d-1)/2})|U|=2h|U|.
\]
Here each point outside $E$ was charged either to the missed
set or to some selected deficit. The bound is on total selected
volume and requires no pointwise overlap estimate. Absorb using $|U|\le |E|+|U\setminus E|$ for small $\delta$,
then exhaust the open halo by finite unions. The matching lower
bound follows from Theorem~\ref{art:unit} since these bases
differentiate by comparison with balls. Here $v\asymp\delta$
when $\alpha=1-\delta$ is close to one. For the remaining range
use weak type $(1,1)$ by ball comparison and
$C_\B(\alpha)\ge1/\alpha$.
\end{proof}

For Euclidean balls this proves \cite[Conjecture~1(b)]{SolHP}.
For $d\ge2$ we have $2/(d+1)>1/d$, so
$(C_\B(\alpha)-1)/v^{1/d}\to0$ as $\alpha\uparrow1$.
Consequently the two-sided estimate in part~(a) fails, although
both upper bounds in \cite[Problem~8]{Overview} hold near one.
Neither single power is an upper bound on the full interval
$0<\alpha<1$ for $d\ge2$, since $C_\B(\alpha)-1\ge v$ as
$v\to\infty$. In dimension one the two powers agree globally.

For the ball comparison used here, the enclosing ball has volume
at most $K^d$ times that of the body. The weak $(1,1)$ bound on
balls follows by taking a disjoint sublist greedily in decreasing
radius and covering every discarded ball by a triple. In particular
Theorem~\ref{rev:cover} gives $A(h)\asymp h^{-(d-1)/2}$ for each
of these bodies in $d\ge2$.

\subsection{Doubling measures and interior balls}\label{art:weight}

\begin{theorem}\label{art:w}
Let $\B$ be a family of nonempty bounded open sets and let $\mu$ be a locally finite Borel measure on $\R^d$ with
$0<\mu(2B)\le D\mu(B)<\infty$ on all balls. Suppose that for each
$x\in R\in\B$ and $0<r\le\diam R$, $R\cap B(x,r)$ contains a ball
of radius $\theta r$ for a fixed $\theta>0$. For the uncentered
maximal operator using $\mu$ both in the averages and in the test,
\[
 \mu(\{M_{\B,\mu}\ind_E>1-\delta\}\setminus E)
      \le C\delta^{b}\mu(E),\qquad 0<\delta<1/2 ,
\]
where $C,b>0$ depend only on $d,D,\theta$.
\end{theorem}
\begin{proof}
It suffices to treat finitely many witnessing regions. Put $a=\max(1,\log_2 D)$,
and fix $k\ge1$ so $12\sqrt d\,2^{-k}<\theta$. For $x\in R$ and
$0<r\le L=\diam R$ proceed as follows. Enclose $B(x,r)$ in a cube $Q$ of side comparable to $r$
in one of $3^d$ adjacent dyadic grids. Indeed at scale $2^j$ use
translations $(-1)^j2^j v$ of the usual partition, with
$v\in\{0,1/3,2/3\}^d$ fixed through the scales. Consecutive
translations differ by an integer multiple of the finer side in
each coordinate, so the partitions nest. At $6r<2^j\le12r$ the
three sets of cuts in each coordinate are spaced $2^j/3>2r$
apart. Thus a shift avoiding the projected ball exists in each
coordinate. Use half-open cubes. Take the descendant $P$ exactly $k$ generations
below $Q$ containing the center of the interior ball. Its diameter is
strictly less than $\theta r$, so $P\subset R$. From the center
of $P$, dilating its inscribed ball by factors $4\sqrt d\,2^k$
and $4L/\ell(P)$ covers $Q$ and $R$, respectively, where $\ell(P)$
denotes its side length. Iterating doubling gives
\[
 \mu(P)\ge c_0\mu(Q),\qquad \mu(P)\ge c_1(r/L)^a\mu(R).
\]
Here $c_0=\tfrac12 D^{-\lceil\log_2(4\sqrt d\,2^k)\rceil}$
suffices. For the second inequality use
$\ell(P)>6\cdot 2^{-k}r$ and $D^{\lceil\log_2 u\rceil}\le
D u^a$ for $u\ge1$. For $r=2^{-j'}L\ge\delta^{1/(2a)}L$, $j'\ge0$, the witness
condition gives $\mu(P\setminus E)\le C_1\sqrt\delta\,\mu(P)$.

Mark $Q$ whenever it has such a descendant with relative
defect at most $C_1\sqrt\delta$ and relative mass at least $c_0$.
Fix one such descendant for each marked cube. Every observer in
the union belongs to at least
\[
 N=\left\lceil\frac{\log_2(1/\delta)}{2a\,3^d k}\right\rceil
\]
distinct marked cubes in one grid and one generation class modulo
$k$. Indeed, halving $r$ halves the selected side $2^j$, so we
have at least $\log_2(1/\delta)/(2a)$ distinct scales before
pigeonholing. Retain only the finite range of scales needed for the
finite witnesses and take $\delta$ small enough that $C_1\sqrt\delta<1/2$.

In a fixed grid and class start with the disjoint maximal marked cubes.
Their total measure is at most $2\mu(E)/c_0$, since each
chosen descendant has at least half of its measure in $E$ and
these descendants are disjoint. In each remove its
chosen descendant and continue with maximal strictly smaller
marked cubes outside that descendant. Nesting and the residue class
ensure that any smaller marked cube is contained in the removed
descendant or disjoint from it. The mass of the active cubes decays
by a factor at most $1-c_0$ per step. The removed descendants are disjoint,
so their total mass outside $E$ is at most $2C_1\sqrt\delta\,\mu(E)$.
If a point in $N$ marked cubes avoids the removed descendants, each
step visits the largest remaining marked cube containing it. Such
points therefore belong to the $N$th active union, of measure at
most $2(1-c_0)^{N-1}\mu(E)/c_0$. Summing over the $3^d k$ choices
gives the asserted bound with
\[
 b=\min\left(\tfrac12,\frac{-\log_2(1-c_0)}{2a\,3^d k}\right).
\]
For the remaining $\delta<1/2$, enclose each $R$ in a ball of
radius $2L$ centered in $R$. The ball from the interior condition
at $r=L$ has radius $\theta L$ and lies in $R$, so doubling compares
the enclosing ball with $R$ in measure. For a finite list of enclosing balls use the greedy disjoint
selection just described. Doubling bounds the mass of triples by
$D^2$ times the selected mass, which is bounded by a fixed multiple
of $\mu(E)$ by success and disjointness. Finite exhaustion finishes.
\end{proof}

Cubes and balls have this interior property. More generally, if
$R$ is open and convex with an inscribed ball of radius
$\theta\diam R$, contract the ball toward $x$ by $r/\diam R$.
The result lies in $R\cap B(x,r)$ and has radius $\theta r$.

The cube convention for doubling in \cite{WeightedHP} implies
the hypothesis on balls. For $B=B(x,r)$ take the concentric cube
$Q$ of side $r/\sqrt d$. Then $Q\subset B$ and
$2B\subset2^m Q$ for $2^m>4\sqrt d$. Iterate cube doubling,
noting that a null cube would force the nonzero measure to
vanish on all of $\R^d$.

On any bounded box approximate an indicator restricted
to a larger box in $L^1(\mu)$ by continuous functions, using regularity.
For a nonnegative integrable error $g$, the same disjoint
selection gives
$\mu(\{M_{{\rm ball},\mu} g>\lambda\})\le D^2\|g\|_1/\lambda$.
Every cube is enclosed in a ball of comparable $\mu$-measure,
so this bounds the maximal error for cubes as well. Apply the
estimate to the approximation error, and use Chebyshev for
its point value. The resulting upper oscillation vanishes
almost everywhere, so the cube halo contains almost all of its input. Consequently
the cube constant tends to one, answering \cite[Problem 12]{Overview}
and the question raised in \cite{WeightedHP}. This uses no
$A_\infty$ assumption. The conclusion holds equally for closed
cubes. Approximate a closed cube from outside by decreasing
concentric open cubes, and an open cube from inside by increasing
concentric closed cubes. The observer belongs to the approximants
eventually and the indicator averages converge by continuity of
measure. Thus both conventions give the same strict halos.
The exponent obtained here is generally small.

\section*{Acknowledgments}
The author conceived the research and devised its mathematical
framework. AI tools were used to assist with mathematical
deductions and manuscript preparation.

\end{document}